\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.24in,textheight=9.06in,centering,headsep=17pt]{geometry}
\usepackage{amsmath,amssymb,booktabs,microtype}
\usepackage[pdfencoding=auto,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1,hidelinks]{hyperref}
\hypersetup{
 pdftitle={The symmetric torus degree of AND and the cost of endpoint parity},
 pdfauthor={Kevin Cui},
 pdfsubject={Polynomial approximation modulo one and dyadic products},
 pdfkeywords={torus polynomials, integer relations, Hamming layers, symmetric Boolean functions, polynomial approximation},
 pdflang={en-US},pdfdisplaydoctitle=true
}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\dist}[1]{\left\|#1\right\|_{\R/\Z}}
\title[Symmetric torus degree of AND]{The symmetric torus degree of AND and the cost of endpoint parity}
\author{Kevin Cui}
\date{December 28, 2026}
\subjclass[2020]{Primary 68Q17, 41A10. Secondary 05A20, 11C08, 15A69}
\keywords{Torus polynomials, integer relations, Hamming layers, symmetric Boolean functions,
polynomial approximation}
\thanks{See the sections on verification, relation to earlier work, and AI disclosure at the end.}
\makeatletter
\renewcommand{\@settitle}{\begingroup\centering\large\bfseries\@title\par\endgroup}
\renewcommand{\@setauthors}{\begingroup\centering\small\normalfont\authors\par\endgroup}
\makeatother

\begin{document}
\begin{abstract}
We determine the symmetric torus degree of AND to within an
additive constant on an interval of exponentially small errors.
Write \(T=(n\ln 2+2\ln(1/\epsilon))/\ln 7\).
If \(7n/10\le T\le105n/116\), the minimum degree of a polynomial in
Hamming weight approximating half the AND function modulo one to
error \(\epsilon\) is \(T+O(1)\). The exponential error rate as a
function of relative degree is convex with infinitely many affine
intervals. A complex evaluation gives explicit approximants and
detects the parity of the last coordinate of an integer relation
among polynomial values. Imposing odd parity can increase the
minimum nonzero coefficient norm exponentially. This disproves
a conjecture of Krishan and Vishwanathan. As the allowed degree
\(d\) decreases from \(n-1\), the first failure occurs at
\(n-d-1\sim(n/(2\sqrt\pi))^{2/3}\). At that scale a Gaussian
limit describes the contribution of several simultaneous parity
constraints. For errors \(n^{-\alpha+o(1)}\) with fixed
\(\alpha>0\), one-sided prediction from binomial moments and a backward
interpolation argument give degree \(n^{\min(\alpha,1/2)+o(1)}\)
for every single Hamming layer. We apply the prediction argument
to the precision of a single dyadic product.
\end{abstract}
\maketitle
\markboth{Kevin Cui}{Symmetric torus degree of AND}

\section{Introduction}

How well can a polynomial \(P\) distinguish the last point of the
integer grid \(0,\ldots,n\) from the preceding ones, if we observe
only its value modulo one? The problem asks for \(P(0),\ldots,P(n-1)\)
close to integers and \(P(n)\) close to a half-integer.
It is the symmetric torus approximation problem for AND. Bhrushundi,
Hosseini, Lovett and Rao \cite{bhlr} introduced torus polynomials
in connection with circuit lower bounds. Krishan and Vishwanathan
\cite{kv} developed a method for this problem based on integer
relations between polynomial values.

Given \(d<n\), a nonzero vector \(v\in\Z^{n+1}\) satisfying
\[
 \sum_{j=0}^n v_j P(j)=0\qquad(\deg P\le d)
\]
gives an error lower bound \(1/(2\sum_j|v_j|)\) whenever \(v_n\)
is odd. The question is whether one can impose this parity without
paying for it in the norm. Krishan and Vishwanathan
\cite[Conjecture~32]{kv} conjectured that there is always a shortest
relation with \(v_n=1\).

\subsection{An exponential cost and an additive degree estimate}
We show that the odd endpoint requirement can increase the minimum
norm by a factor exponential in \(n\). The same obstruction leads
to an explicit construction for the original approximation problem.

\begin{theorem}[Degree of AND]\label{th:additive}
Set \(T=(n\ln2+2\ln(1/\epsilon))/\ln7\).
If \(7n/10\le T\le105n/116\), the least degree of a real
polynomial \(P\) satisfying
\[
 \max_{0\le j\le n}\dist{P(j)-\ind_{j=n}/2}\le\epsilon
\]
is \(T+O(1)\), with an absolute additive constant. Here
\(\dist{x}\) is the distance to the nearest integer.
\end{theorem}

The proof in Section~\ref{sec:rates} evaluates relations at a
root of \(2z^2+3z+2\). This polynomial also occurs in our first
finite counterexample. The evaluation specifies a vector of errors
that can be integrated by polynomial interpolation. In the other
direction we construct integer polynomials with odd endpoints
whose maximum modulus on the circle occurs at the same root and
its conjugate. Two fixed blocks suffice for the displayed interval.

More generally, for \((d+1)/n\to t\), the optimal error for AND
is \(\exp(-n\Phi(t)+o(n))\), where \(\Phi\) is a strictly increasing
convex function. We determine infinitely many affine intervals of
\(\Phi\) accumulating at \(t=1\), and the sharp order of the gap
to an entropy upper bound there. Theorem~\ref{th:linear} includes
Theorem~\ref{th:additive}, and Theorem~\ref{th:rate} gives the
general rate function.

\subsection{A threshold for the conjecture}
Write \(q=n-d-1\), so the space of relations has dimension \(q+1\).
At \(q=0\) the only shortest relations are the two signs of the
coefficient vector of \((1-z)^n\).
The next result locates the end of the initial range of validity
of the conjecture.

\begin{theorem}[First failure]\label{th:informal}
For every sufficiently large \(n\), some \(d\) has no shortest
relation with odd last coordinate. The least \(q\) for which this
happens is asymptotic to
\[
                      (n/(2\sqrt\pi))^{2/3}.
\]
The same asymptotic holds for the first failure of the unit
endpoint condition.
\end{theorem}

Section~\ref{sec:endpoint} gives a finite counterexample at
\(n=33,\ d=27\), with a proof using two evaluations on the unit
circle. There the minimum norm increases from \(10{,}022{,}580\)
to \(10{,}073{,}820\) on imposing odd parity. The best single
relation still underestimates the true error by a factor exceeding
\(1.18\). We compute the exact optimum and the optimal residues.

The proof in Theorem~\ref{th:first} starts with
\(W=(1-z)^{n-q}(1+z)^q\). Its modulus on the circle has two maxima.
At both maxima, \(x=z/(1+z)^2\) equals \(a=n/(4q)\).
Multiplication by \(x-A\) for an integer \(A\) close to \(a\)
preserves integrality and can reduce the coefficient norm.
We prove that the first competing relation must have this form.
A Gaussian limit for the coefficient norm determines the constant
in Theorem~\ref{th:informal}. Integer rounding matters,
since both endpoints of \(W(x-A)\) have magnitude \(|A|\).

The error itself presents a further question. For \(q=o(n^{2/3})\),
the single relation \(W\) gives the optimum for AND up to a factor
\(1+o(1)\). At \(q\asymp n^{2/3}\), we obtain a continuous limiting
formula in the two parameters \(a/\sqrt q\) and \(a\bmod 2\).
There are sequences on which \(W\) is shortest but the optimum
exceeds its lower bound by a factor bounded away from one
(Theorem~\ref{th:profile}). The proof uses all the parity conditions
on a lifted error vector. The conditions can be imposed successively
with a summable bound on the cost of the later corrections.

\subsection{Degree at inverse-polynomial error}
For larger errors we ask how far the degree can fall.
For a profile \(g\colon\{0,\ldots,n\}\to\R\) put
\[
 D_\epsilon(g)=\min\big\{\deg P:P\in\R[X],\
       \max_{0\le j\le n}\dist{P(j)-g(j)}\le\epsilon\big\},
\]
with the maximum over integers and constant functions assigned
degree zero. In the convention of \cite{bhlr}, the symmetric torus
degree of a Boolean function with weight profile \(f\) is
\(D_\epsilon(f/2)\). Indeed the elementary symmetric polynomial of
degree \(j\) on the Boolean cube equals \(\binom{|x|}{j}\).
Multilinearization preserves symmetry, and substitution of
\(\sum_i x_i\) for the weight gives the converse.

Let \(\Delta_w(x)=\ind_{|x|=w}\), so that
\(\Delta_n=\mathrm{AND}_n\). We identify a symmetric function
with its weight profile. Over the reals an endpoint and a central
layer have different approximation costs \cite{paturi,dw}.
Modulo one, they have the same degree exponent throughout the
following range. Logarithms without subscripts are natural.
\begin{theorem}\label{th:layers}
Let \(n\ge2,\ 0<\epsilon<1/4\), and put \(K=\min\{n,\epsilon^{-2}\}\).
For absolute constants \(c,C>0\),
\begin{equation}\label{eq:layers}
 c\sqrt{\frac{K}{\log(2+K)}}\le D_\epsilon(\Delta_w/2)
 \le C\min\left\{\frac{\log(n+1)}{\epsilon},\
       \sqrt{n\log(1/\epsilon)},\ n\right\}.
\end{equation}
If \(\log(1/\epsilon)/\log n\to\alpha\in[0,\infty)\), then
\[
 \lim_{n\to\infty}\frac{\log D_\epsilon(\Delta_w/2)}{\log n}
       =\min\{\alpha,1/2\}.
\]
\end{theorem}

Bhrushundi et al. \cite{bhlr} obtained
a counting bound for the family of layers and a prime-based
construction for individual layers. Krishan and Vishwanathan
\cite[Theorem~7]{kv} proved a symmetric degree lower bound
\(\Omega(\sqrt{n/\log n})\) for AND at error \(1/(20n)\).
For every fixed \(C_0>0\), Theorem~\ref{th:layers} gives this order
at error \(C_0/\sqrt n\), with a constant depending on \(C_0\).
For instance, at error \(n^{-1/3}\) it gives degree
\(n^{1/3+o(1)}\). Applying the earlier endpoint theorem to a
restriction of length of order \(n^{1/3}\) gives only a lower bound
of order \(n^{1/6}/\sqrt{\log n}\).

The distinction between symmetric and unrestricted approximants
matters. Osaki and Mori \cite{om} give unrestricted torus degree
\(O(\log(n/\epsilon))\) for AND. Thus at every fixed positive inverse power
of \(n\), the symmetric degree grows polynomially while the unrestricted
degree is at most logarithmic. For interactions between symmetry and modular
circuits see Krishan and Sarma \cite{ks}. No lower bound for unrestricted
circuits follows from our symmetric degree estimates.

To prove the lower bound we use all the moment vectors of binary
strings. Given a prefix, we can test the unknown tail by
evaluating a translated polynomial against the entire string and
subtracting the prefix. The test predicts the next bit. Centering
the tail makes the typical squared error proportional to its length,
so it costs few additional bits to correct the wrong predictions.
This is the source of the scale \(\epsilon^{-2}\)
in \eqref{eq:layers}. For two-sided tests a rank argument over
\(\mathbb F_2\) admits larger alphabets (Theorem~\ref{th:hankel}).

For the upper bound we use the same freedom to translate on the grid.
A polynomial with small squared mass to the right of zero supplies
a correction at one site. After squaring this polynomial, a backward
pass treats an arbitrary real profile, with a uniform error independent
of the size of the intermediate integer lifts
(Theorem~\ref{th:universal}). At higher accuracy, Section~\ref{sec:high}
also constructs integer witnesses with a unit endpoint without
requiring them to minimize the norm.

\subsection{Application to dyadic products}
The exponent in Theorem~\ref{th:layers} is independent of the layer.
This changes if the approximant must be a
single product \(Z(x)=\prod_{i=1}^n v_i(x_i)\) whose values lie in
\(2^{-b}\Z\). The factors are arbitrary real vectors. Denote the
minimum \(b\) at tolerance \(\epsilon\) modulo one for the target
\(g(h)=\beta\ind_{h\in S}\) by \(B_\epsilon(n,S,\beta)\). This
representation is motivated by a finite-precision problem in
arithmetic tensor geometry \cite{atg,cui}.

\begin{theorem}[Location law]\label{th:locations}
Let \(S=S_n\subseteq\{0,\ldots,n\}\) be nonempty with
\(|S|=n^{o(1)}\), and put \(R=1+\min\{\max S,n-\min S\}\).
Suppose \(0<\beta\le1/2\), \(0<\epsilon\le\beta/4\), and
\(\log(1/\beta)=n^{o(1)}\). If
\[
 \frac{\log(\beta/\epsilon)}{\log n}\longrightarrow\alpha\in[0,\infty),
 \qquad
 \frac{\log R}{\log n}\longrightarrow\lambda\in[0,1],
\]
then for \(g(h)=\beta\ind_{h\in S}\),
\begin{align}
 D_\epsilon(g)&=n^{\min\{\alpha,1/2\}+o(1)},\label{eq:dexp}\\
 B_\epsilon(n,S,\beta)&=n^{\min\{2\alpha,\lambda\}+o(1)}.\label{eq:bexp}
\end{align}
\end{theorem}

For example take \(\beta=1/2\) and \(\epsilon=n^{-1/3}\).
The table lists exponents of \(n\). The product for \(\{0\}\) can
in fact be exact with one fractional bit.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Accepted weights & Symmetric degree & Product precision\\
\midrule
\(\{0\}\) & \(1/3\) & \(0\)\\
\(\{\lfloor\sqrt n\rfloor\}\) & \(1/3\) & \(1/2\)\\
\(\{\lfloor n/2\rfloor\}\) & \(1/3\) & \(2/3\)\\
\(\{0,n\}\) & \(1/3\) & \(2/3\)\\
\bottomrule
\end{tabular}
\end{center}
The proof of \eqref{eq:bexp} uses the decoder of
Section~\ref{sec:moments} along a sequence of coordinate flips.
Valuations determine the direction of the flips. We exclude the distances
between accepted weights to make the remaining tests
one-sided. Section~\ref{sec:products} gives the details, including
an exact precision formula for a single layer at large modulus.

\subsection{Scope}
None of the results assumes that a polynomial approximating a
symmetric function may be symmetrized modulo one. Averaging lifts
can destroy integrality. For example, Tanaka \cite{tanaka} reports
unrestricted approximants for general symmetric profiles using
different coefficients on individual bits. Our interpolation in
Section~\ref{sec:upper} uses a single polynomial in the weight.
We do not restrict the integer part of its values, a condition
studied separately by Wesonga \cite{wesonga}.

\section{The shortest vector need not have an odd endpoint}\label{sec:endpoint}

For \(0\le d<n\) write
\[
 M(n,d)_{ji}=\binom ij\qquad (0\le j\le d,\ 0\le i\le n)
\]
and let \(L(n,d)\) consist of the integer vectors \(v\) with
\(M(n,d)v=0\). This is the matrix \(\widehat M(n,d)\) of
Krishan and Vishwanathan \cite[Construction~5]{kv}. Their
Conjecture~32 \cite{kv}, numbered Conjecture~4 in \cite{kvpre},
predicts that some shortest nonzero vector of \(L(n,d)\) in the
\(\ell_1\) norm has \(v_n=1\).

Associate to \(v\) the polynomial \(V(z)=\sum_{i=0}^n v_i z^i\)
and put \(\|V\|_1=\sum_i |v_i|\). Since the \(j\)-th entry of
\(M(n,d)v\) is \(V^{(j)}(1)/j!\), the condition is exactly
\((1-z)^{d+1}\mid V\). The quotient has integer coefficients.
Reversing the \(n+1\) coordinates preserves both this divisibility
and the norm. Related extremal problems include prescribed
vanishing at one for polynomials of height one \cite{bm} and
minimization of the uniform norm with a monic integer constraint
\cite{bpp}. Here the norm is the sum of absolute coefficients,
and the endpoint condition will depend on the target.

\begin{theorem}\label{th:counter}
For \(n=33,\ d=27\), the minimum nonzero norm is \(10{,}022{,}580\).
The only minimizers are the two signs of
\[
 P(z)=(1-z)^{28}(1+z)^3(2+3z+2z^2).
\]
Both endpoints of \(P\) are \(2\). The least norm among vectors with
odd last coordinate is \(10{,}073{,}820\), attained only by the two
signs of \((1-z)^{28}(1+z)^5\).
\end{theorem}

\begin{proof}
Set \(M_*=10{,}073{,}820\). Take a nonzero \(V\) of degree at most
33, divisible by \((1-z)^{28}\), with \(\|V\|_1\le M_*\).
We classify every such \(V\).

\emph{Two zeros at \(-1\).}
The integer \(V(-1)\) is divisible by \(2^{28}>M_*\), so it is zero.
The factorization at \(1\) now gives \(2^{28}\mid V'(-1)\).
Subtracting \(33/2\) from each index in the derivative sum gives
\[
 |V'(-1)|=\left|\sum_{i=0}^{33}(i-33/2)(-1)^{i-1}v_i\right|
 \le (33/2)M_*<2^{28}.
\]
Thus \(V=(1-z)^{28}(1+z)^2 H(z)\), where
\(H=h_0+h_1 z+h_2 z^2+h_3 z^3\) is integral.

\emph{Two values on the circle.}
Write \(W_j=(1-z)^{33-j}(1+z)^j\). Expanding \(H\) in this basis
after removing the common factor gives
\[
 8V=A W_2+B W_3+C W_4+D W_5,
\]
where
\[
 \begin{array}{ll}
 A=h_0-h_1+h_2-h_3,& B=3h_0-h_1-h_2+3h_3,\\
 C=3h_0+h_1-h_2-3h_3,&D=h_0+h_1+h_2+h_3 .
 \end{array}
\]
Choose \(z=(\mathrm it-1)/(\mathrm it+1)\), \(t>0\).
Then \(|z|=1,\ (1+z)/(1-z)=\mathrm it\) and
\(|1-z|=2/\sqrt{1+t^2}\). Since \(|V(z)|\le\|V\|_1\le M_*\),
\[
 |A-Ct^2+\mathrm it(B-Dt^2)|
 \le U(t):=\frac{M_*(1+t^2)^{33/2}}{2^{30}t^2}.
\]
We have \(U(1/5)<1/2\) and \(U(2/5)<7/10\). Both follow by
squaring and comparing integers. Subtract the second expression
from four times the first, taking the real part directly and
dividing the imaginary part by \(t\) first. This yields
\[
 3|A|<4\cdot\tfrac12+\tfrac7{10}<3,\qquad
 3|B|<4\cdot\tfrac52+\tfrac74<12 .
\]
Hence \(A=0\) and \(|B|<4\).

\emph{Reversal.}
The reversal \(z^{33}W_j(1/z)\) is \((-1)^{33-j}W_j(z)\).
The antisymmetric part of \(V\) is therefore \(CW_4/8\).
Its norm is at most \(M_*\). But \(C=4(h_0-h_3)-A\) is a multiple
of four, and \(\|W_4\|_1=25{,}153{,}440>2M_*\). Thus \(C=0\)
and \(H\) is palindromic. Write \(h_0=h_3=a,\ h_1=h_2=3a-k\).
Then \(B=2k\), so \(k\in\{-1,0,1\}\), and
\[
 V=aW_5-kz(1-z)^{28}(1+z)^3.
\]
If \(k=0\), then \(\|W_5\|_1=M_*\) forces \(a=\pm1\).
Otherwise change sign to make \(k=1\).
The norm \(N(a)\) of the last display for \(k=1\) is a convex
function of the real variable \(a\). Direct expansion gives
\[
\begin{array}{c|rrr}
\toprule
 a&1&2&3\\
\midrule
 N(a)&13{,}323{,}900&10{,}022{,}580&17{,}282{,}580\\
\bottomrule
\end{array}
\]
For example, with
\(w_j(i)=\sum_{\ell=0}^j(-1)^{i-\ell}\binom j\ell
\binom{33-j}{i-\ell}\) and out-of-range binomial coefficients zero,
the three sums are \(\sum_{i=0}^{33}|(4a-1)w_5(i)+w_3(i)|/4\).
Convexity leaves only \(a=2\) among integers with \(N(a)\le M_*\).
This gives \(P\). The two pairs just found exhaust the stated
norm range, proving both minima.
\end{proof}

The gap is \(51{,}240\). In particular even replacing the prescribed
last coefficient \(1\) by an arbitrary odd integer does not rescue
the shortest-vector assertion. The obstruction concerns the choice
of a witness. It does not invalidate any lower bound proved without
the conjecture.

\subsection{What the shortest odd relation misses}\label{sec:exact}

For a Boolean profile \(f\) put
\[
 E_{n,d}(f)=\min_{\deg P\le d}\max_{0\le i\le n}
             \dist{P(i)-f(i)/2}.
\]
The minimum exists, since the coefficients in the basis
\(\binom{X}{j}\) may be reduced modulo one. Pairing a lifted
approximation with \(v\in L(n,d)\) gives
\begin{equation}\label{eq:individual}
 E_{n,d}(f)\ge\frac{1}{2\|v\|_1}
 \qquad\text{if }\ \langle v,f\rangle\ \text{is odd}.
\end{equation}
Indeed the polynomial contributes zero and the lift an integer.
For AND this tests just the parity of \(v_n\). The best lower bound
of this form can itself be strict.

We use the following formulation throughout. For \(m=d+1\) and
\(q=n-m\), define
\[
 U_j(z)=(1-z)^m(1+z)^j,\qquad 0\le j\le q .
\]
We identify a polynomial with its coefficient vector padded with
zeros through index \(n\). The \(U_j\) are an integral basis of
\(L(n,d)\), since the change of basis from \(z^j\) to \((1+z)^j\)
is unitriangular.
\begin{lemma}[Prescribed parities]\label{lem:parities}
Twice \(E_{n,d}(f)\) is the least \(\|e\|_\infty\) of a real
vector such that
\begin{equation}\label{eq:parities}
 t_j=\langle U_j,e\rangle\in\langle U_j,f\rangle+2\Z
 \qquad(0\le j\le q).
\end{equation}
\end{lemma}
\begin{proof}
Every doubled signed error \(e=f-2P+2b\), with \(b\) integral,
satisfies \eqref{eq:parities}. Conversely, the \(m\)-th forward
differences of \(y=(f-e)/2\) are integral. Indeed the coefficient
vectors of \(z^i(1-z)^m\), up to sign, take exactly these differences.
Interpolate \(y\) at nodes \(0,\ldots,m-1\) by a polynomial \(P\)
of degree at most \(m-1\). The next value of \(y-P\) is integral
if the preceding \(m\) values are, since the last coefficient of a
forward difference is one. Induction proves the claim.
\end{proof}

\begin{theorem}\label{th:exact}
At \(n=33,\ d=27\),
\[
 E_{33,27}(\mathrm{AND})=\frac{69{,}437}{1{,}178{,}260{,}386{,}732}.
\]
This is more than \(1.18\) times the strongest bound
\eqref{eq:individual}. The optimal residues on the grid are unique
up to simultaneous negation and require degree \(27\).
\end{theorem}

\begin{proof}
Put \(D=69{,}437/589{,}130{,}193{,}366\). Suppose
\(\|e\|_\infty\le D\) in Lemma~\ref{lem:parities}. Then
\(t_0,\ldots,t_4\) are even and \(t_5\) is odd. Negating \(e\)
if necessary, take \(t_5>0\). For each row \(a\) in
Table~\ref{tab:cuts}, set \(V_a=\sum_{j=0}^5a_jU_j\). We have
\[
 |a\cdot t|\le\lfloor D\|V_a\|_1\rfloor .
\]
The entries in the last two columns can be checked by expanding
\(\sum a_j(1+z)^j\) and taking 28 successive differences, padding
with zeros at both ends each time.

\begin{table}[ht]
\centering\small
\caption{Nine inequalities for the integer vector \(t\).}\label{tab:cuts}
\setlength{\tabcolsep}{5.4pt}
\begin{tabular}{@{}r rrrrrr rr@{}}
\toprule
 & \(a_0\)&\(a_1\)&\(a_2\)&\(a_3\)&\(a_4\)&\(a_5\)
 &\(\|V_a\|_1\)&\(\lfloor D\|V_a\|_1\rfloor\)\\
\midrule
1&0&0&0&0&0&1&10\,073\,820&1\\
2&0&0&0&0&1&0&13\,126\,560&1\\
3&0&0&0&1&$-1$&2&10\,022\,580&1\\
4&0&0&1&1&2&$-2$&55\,808\,760&6\\
5&0&0&1&$-4$&4&0&56\,804\,562&6\\
6&0&1&$-2$&8&$-5$&1&90\,090\,540&10\\
\addlinespace
7&112&$-368$&2920&1488&20341&$-60333$&589\,130\,193\,366&69\,437\\
8&$-68$&44&$-776$&2392&$-67$&$-5525$&77\,992\,682\,070&9192\\
9&$-36$&684&$-2400$&8416&$-553$&$-20111$&262\,557\,874\,722&30\,946\\
\bottomrule
\end{tabular}
\end{table}

Rows 1--3 force \(t_5=1,\ t_4=0,\ t_3=-2\).
Rows 4 and 5 imply \(|t_2-4|,|t_2+8|\le6\), hence \(t_2=-2\).
Row 6 gives \(|t_1-11|\le10\), so \(t_1\ge2\).
Rows 7 and 8 imply
\[
 112t_0\ge368t_1-288,\qquad 68t_0\le44t_1+435.
\]
Consequently \(20{,}096t_1\le68{,}304\), so \(t_1=2\) and \(t_0\ge4\).
Row 9 gives \(36t_0\le171\), leaving
\[
 t=(4,2,-2,-2,0,1).
\]
For row 7 we now have \(a\cdot t=-69{,}437=-D\|V_a\|_1\).
This proves the lower bound.

For the same row write \(p_i=[z^i]V_a\). Its zeros occur precisely
at the five indices \(I=\{7,12,16,20,24\}\). Equality forces
\(e_i=-D\operatorname{sgn}(p_i)\) off \(I\).
For the five remaining values set \(e_i=-Ds_i\), where
\begin{align*}
 (s_7,s_{12},s_{16})&=\left(\frac{22158137}{138110193},
 -\frac{90125797}{207616630},\frac{14678092}{59368635}\right),\\
 (s_{20},s_{24})&=\left(\frac{1400723983}{1453316410},
 -\frac{5644239}{5902145}\right).
\end{align*}
All have modulus below one. Direct substitution gives
\[
 \left(\sum_{k=0}^{28}(-1)^k\binom{28}{k} e_{i+k}\right)_{i=0}^5
     =(4,-2,-2,6,-8,7).
\]
These have the required parities, giving the upper bound.
The difference of any two normalized optimizers has zero 28th
differences and is supported on \(I\). It is a polynomial of degree
at most 27 vanishing at 29 nodes, hence zero. Finally the 27th
difference at zero of \((f-e)/2\) is
\(133886561759/124967010714\), which is nonintegral.
Adding integers cannot make this difference vanish.
The comparison follows from \(10{,}073{,}820D>1.18\) and
Theorem~\ref{th:counter}.
\end{proof}

\section{Where the shortest relation changes}\label{sec:transition}

The finite example raises two questions. Does the failure persist
for large grids? Does a shortest odd relation, when available, give
the right approximation error? We first determine where the
shortest relation changes as the allowed degree decreases from \(n-1\).

Write
\begin{equation}\label{eq:scales}
 m=d+1,\qquad q=n-m,\qquad
 W=(1-z)^m(1+z)^q,\qquad x=\frac{z}{(1+z)^2}.
\end{equation}
Products such as \(Wx\) will only be used when they are polynomials.
For \(q\ge1\) put
\begin{equation}\label{eq:lambda}
 a=\frac{n}{4q},\qquad \sigma=\frac{a}{\sqrt q},\qquad
 H=2^n(m/n)^{m/2}(q/n)^{q/2}.
\end{equation}
The number \(H\) is the maximum of \(|W|\) on the unit circle.
Define \(q_{\rm odd}(n)\) as the first \(q\in\{0,\ldots,n-1\}\)
for which all shortest nonzero relations have even last coordinate,
with value \(+\infty\) if there is none. Define \(q_{\rm unit}(n)\)
similarly by the absence of a shortest relation with last coordinate
one.

\begin{theorem}[First failure]\label{th:first}
Both thresholds are finite for all sufficiently large \(n\), and
\begin{equation}\label{eq:first}
 q_{\rm unit}(n)\sim q_{\rm odd}(n)\sim
                  \left(\frac{n}{2\sqrt\pi}\right)^{2/3}.
\end{equation}
More precisely, put \(\sigma_*=\sqrt\pi/2\).
\begin{enumerate}
\item If \(\liminf \sigma>\sigma_*\), the only shortest relations
are eventually \(\pm W\). This also holds at \(q=0\).
\item Suppose \(\sigma\to s\in[7/8,\sigma_*)\), and let \(A\)
be an even integer that may vary with \(n\). If \(a-A\to0\),
the only shortest relations are eventually \(\pm W(x-A)\).
Both endpoints have magnitude \(A\). The shortest relations with
odd endpoint are eventually just \(\pm W\), and
\[
 \frac{\|W(x-A)\|_1}{\|W\|_1}\ \longrightarrow\
                   \frac{2s}{\sqrt\pi}.
\]
If \(a-A\to1/2\), the only shortest relations are eventually
\(\pm W\).
\end{enumerate}
\end{theorem}

The two alternatives in part 2 can occur with the same limiting
ratio \(q/n^{2/3}\). The extra variable is the position of \(n/(4q)\)
relative to the integers. To see why it appears, write \(z=-e^{i\theta}\).
Then \(x=1/(4\sin^2(\theta/2))\) takes the value \(a\) at the two
maxima of \(|W|\). Subtracting an integer near \(a\) suppresses
both maxima. The scale of variation of \(x\) across each maximum
is \(\sigma\). We need to compare coefficient norms, which requires
more than an estimate of these maxima.

\subsection{Reducing the dimension of the comparison}
Let \(\tau=(1-z)/(1+z)\) and define the isometry
\(JV=(-1)^m z^n V(1/z)\). Its two eigenspaces in the real relation
space have bases
\begin{equation}\label{eq:split}
 Wx^j\quad(0\le2j\le q),\qquad
 W\tau x^j\quad(0\le2j+1\le q),
\end{equation}
respectively. Indeed \(x(1/z)=x(z)\), \(\tau(1/z)=-\tau(z)\),
and the orders at \(-1\) run from \(q\) down to zero.
After division by \((1-z)^m\), all these polynomials begin with
\(z^j\) with coefficient one. Hence an integral vector in either
eigenspace has integral coordinates in the corresponding basis,
by successive subtraction. For a general integral vector the two
projections \((V\pm JV)/2\) have half-integral coordinates and
norm at most \(\|V\|_1\).

\begin{lemma}\label{lem:degreecut}
Suppose \(1\le q\le n/2\). If \(R\) is a real polynomial of degree
\(k\) with leading coefficient \(b\), then
\begin{equation}\label{eq:degreecut}
 \frac{\|WR(x)\|_1}{H}\ge |b|(c\sigma\sqrt k)^k,\qquad
 \frac{\|W\tau R(x)\|_1}{H}\ge
       \sqrt{4a-1}\,|b|(c\sigma\sqrt k)^k
\end{equation}
whenever the corresponding product is a polynomial.
Here \(c>0\) is absolute and the power at \(k=0\) means one.
\end{lemma}
\begin{proof}
Use the arc where \(x=a(1+v)\), \(v\ge0\).
There \(|\tau|=\sqrt{4x-1}\) and
\[
 \ln(|W|/H)=\frac m2\ln(1+nv/m)-\frac n2\ln(1+v).
\]
Its derivative with respect to \(v\) is
\(-nqv/(2m(1+v)(1+nv/m))\ge-qv\).
Consequently \(|W|\ge He^{-k/2}\) on
\([a,a+\sigma\sqrt k]\) in the \(x\) coordinate.
For \(k\ge1\), take the \(k\)-th difference of \(R\) with mesh
\(\sigma/\sqrt k\) across that interval. Its magnitude is
\(|b|k!(\sigma/\sqrt k)^k\), at most \(2^k\) times the maximum of
\(|R|\) there. Use \(k!\ge(k/e)^k\) and bound each evaluation of
the product by its coefficient norm. For \(k=0\) evaluate at \(x=a\).
\end{proof}

We shall prove \(\|W\|_1=O(H)\) when \(q=o(n)\). It follows from
Lemma~\ref{lem:degreecut} that whenever \(\sigma\) stays bounded
below by a positive constant, every integral relation of norm
\(O(H)\) eventually has zero negative projection. Indeed
\(\sqrt{4a-1}\to\infty\) and the other factor in
\eqref{eq:degreecut} is bounded away from zero uniformly in \(k\).
The positive projection has bounded degree in \(x\). If
\(\sigma\to\infty\), only multiples of \(W\) remain. If
\(\sigma\to s\in(0,\infty)\) and \(a-A\) stays bounded for integers
\(A\), the remaining candidates have the form
\begin{equation}\label{eq:finite}
 W R(x-A),\qquad R\in\Z[Y]\ \text{in a fixed finite set}.
\end{equation}
In fact \(|R|\) is bounded on \([a-A,a-A+\sigma]\) by the same
arc estimate with \(v\le1/\sqrt q\). Interpolation at a bounded
number of separated points bounds every coefficient.

\subsection{A coefficient norm at two maxima}
Let \(X\) have density \(\phi(u)=e^{-u^2}/\sqrt\pi\), and write
\(H_j(u)=(-1)^j\phi^{(j)}(u)/\phi(u)\) for the Hermite polynomials
in the physicists' convention. In particular \(H_1(u)=2u\).
For \(R(Y)=\sum b_jY^j\) define
\[
 \mathcal N(R)=\mathbb E\left|\sum_j b_j i^j H_j(X)\right|,
 \qquad i^2=-1.
\]
This is a norm on every space of polynomials of bounded degree.

\begin{lemma}[Coefficient limit]\label{lem:fourier}
Suppose \(q\to\infty,\ q=o(n)\). For every fixed real polynomial \(R\),
\begin{equation}\label{eq:fourier}
 \frac{\|W R((x-a)/\sigma)\|_1}{H}
    \longrightarrow \frac4\pi\,\mathcal N(R).
\end{equation}
Convergence is uniform on compact sets of coefficients of bounded
degree. In particular \(\|W\|_1/H\to4/\pi\).
For bounded \(q\ge1\) we still have \(\|W\|_1=O(H)\).
\end{lemma}
\begin{proof}
Put \(Y=(x-a)/\sigma\) and \(V=WR(Y)\).
On the positive half of the circle write \(z=-e^{i\theta}\),
\(u=\sin(\theta/2),\ v=\cos(\theta/2)\), and
\(u_*=\sqrt{q/n},\ v_*=\sqrt{m/n},\ \theta_*=2\arcsin u_*\).
Removing the linear phase gives
\[
 F(\theta)=e^{-in\theta/2}V(-e^{i\theta})/H
  =(-i)^q B(\theta)R(Y),\quad
 B=(u/u_*)^q(v/v_*)^m,\quad Y=\sqrt q\,((u_*/u)^2-1).
\]
Set \(t=\sqrt n(\theta-\theta_*)\). For bounded \(t\),
\begin{equation}\label{eq:local}
 B=e^{-t^2/4}+o(1),\qquad Y=-t+o(1).
\end{equation}
Indeed \(\log B\) has first two derivatives \(0,-n/2\) at
\(\theta_*\), and its third derivative on this scale is
\(O(n^{3/2}(q^{-1/2}+m^{-1/2}))\).
The derivative of \(Y\) with respect to \(t\) is
\(-v(u_*/u)^3\), tending to \(-1\) locally.

We record a domination estimate, also needed for coefficient tails.
For fixed nonnegative integers \(b,h\), the logarithm of
\((u/u_*)^{q-b}(v/v_*)^{m-h}\) vanishes at the maximum of \(B\),
has derivative \(O_{b,h}(\sqrt n)\) there and has second derivative
at most \(-n/8\) on the open arc for large \(n\).
Thus this product is \(O_{b,h}(e^{-c t^2})\).
Since
\[
 |Y|\le\tfrac12 |t|\big(u_*/u+(u_*/u)^2\big),\qquad
 |\partial_t\log B|\le |t|(1+u_*/u)/(4v),
\]
the product rule, with the preceding bound for finitely many
\(b,h\), gives
\begin{equation}\label{eq:taildom}
 |F|+n^{-1/2}|F'|\le C_R e^{-c_R t^2}.
\end{equation}
The same bounds hold by reflection on the negative arc.

For \(y_j=(j-n/2)/\sqrt n\), Fourier inversion and
\eqref{eq:local}--\eqref{eq:taildom} now give, uniformly in \(j\),
\[
 \frac{(-1)^j[z^j]V}{H}=\frac2{\sqrt n}
 \operatorname{Re}\big((-i)^q e^{-i(j-n/2)\theta_*} T(y_j)\big)
 +o(n^{-1/2}),
\]
where the two arcs give conjugate terms and
\[
 T(y)=\frac1{2\pi}\int_{\R}e^{-t^2/4}R(-t)e^{-ity}\,dt
     =\phi(y)\sum_{\ell} b_\ell i^\ell H_\ell(y).
\]
Uniformity follows from convergence in \(L^1(dt)\) of the
rescaled integrands before modulation. The integral identity
follows by differentiating the Gaussian Fourier transform.

On \(|y_j|\le M\), group consecutive indices into blocks of length
\(\lfloor2\pi/\theta_*\rfloor\). This length tends to infinity
and is \(o(\sqrt n)\). Within each block \(T\) changes by \(o(1)\).
The mean of the absolute real part of a rotating complex number
therefore tends to \(2/\pi\) times its modulus, uniformly in the
initial phase, by Riemann summation. The incomplete block contributes
\(o(1)\) after normalization. This gives
\((4/\pi)\int_{-M}^M|T(y)|\,dy\) in the limit.

Finally Parseval applied to \(F,F'\) and \eqref{eq:taildom} gives
\[
 \sum_j(1+y_j^2)|[z^j]V/H|^2=O_R(n^{-1/2}).
\]
The frequencies \(j-n/2\) are mutually orthogonal even for odd \(n\).
Cauchy--Schwarz bounds the normalized coefficient mass outside
\(|y_j|\le M\) by \(O_R(M^{-1/2})\) for \(M\ge1\). Sending \(M\)
to infinity proves \eqref{eq:fourier}. The norm bounds on each
monomial give uniform convergence on compact coefficient sets.

For bounded \(q\), the elementary estimate
\(\|W\|_1\le2^n/\sqrt{\binom nq}=O_q(H)\) suffices.
To see it, set \(K_q(j)=[t^q](1-t)^j(1+t)^{n-j}\).
Double counting gives
\((-1)^j[z^j]W=\binom nj K_q(j)/\binom nq\).
If \(J\) has binomial law with parameters \(n,1/2\), averaging
two copies of the generating function with variables \(t,u\)
gives \((1+tu)^n\). Thus \(\mathbb E K_q(J)^2=\binom nq\), and
Cauchy--Schwarz proves the estimate.
\end{proof}

\subsection{Only a linear factor can improve the norm at the first change}
For \(s>0,\ \delta\in\R\), write
\[
 N_{s,\delta}(R)=\mathcal N(R(\delta+sY)).
\]
By Lemma~\ref{lem:fourier}, if \(\sigma\to s\) and \(a-A\to\delta\)
then
\begin{equation}\label{eq:scaled}
 \|W R(x-A)\|_1/\|W\|_1\longrightarrow N_{s,\delta}(R).
\end{equation}
In particular \(N_{s,\delta}(1)=1\).

\begin{lemma}\label{lem:gap}
For \(s\ge7/8\) and \(R\in\Z[Y]\) of degree at least two,
\(N_{s,\delta}(R)>1\) for every \(\delta\).
\end{lemma}
\begin{proof}
Write \(P(t)=R(\delta+st)\). Its leading coefficient has
magnitude at least \(s^k\), where \(k=\deg R\).
Fourier inversion in the identity for \(T\) above gives
\[
  |P(t)|e^{-t^2/4}\le \mathcal N(P).
\]
When \(k\ge4\), let \(G\) be standard normal and put \(r^2=8/9\).
The monic orthogonal polynomial of degree \(k\) for \(rG\)
has mean square \(k!r^{2k}\), by scaling the Hermite polynomials
and integrating by parts \(k\) times. Hence
\[
 k!(sr)^{2k}\le\mathbb E P(rG)^2
    \le\mathcal N(P)^2\mathbb E e^{r^2G^2/2}=3\mathcal N(P)^2.
\]
The left side exceeds three at \(k=4,\ s=7/8\), and increases
thereafter. At \(k=3\) use the odd part \(P_o\) and the same
pointwise estimate to get
\[
 24s^3\le |P_o(3)-3P_o(1)|
          \le(e^{9/4}+3e^{1/4})\mathcal N(P).
\]
This again gives a strict inequality.

For \(k=2\), take the real part inside the absolute value in
\(\mathcal N(P)\). Since \(H_2(X)\) has law \(2(G^2-1)\),
\[
 \mathcal N(P)\ge 2s^2\inf_b\mathbb E|G^2-b|
     =8s^2 u\varphi(u),
\]
where \(\varphi\) is the standard normal density and \(u\) is the
median of \(|G|\). Indeed a median minimizes absolute deviation,
and integrating \(G^2\operatorname{sgn}(|G|-u)\) gives
\(4u\varphi(u)\). We have \(1/2<u<1\) by integrating the density
(use \(e^{-y^2/2}\ge1-y^2/2\) for the upper endpoint).
Thus \(8s^2u\varphi(u)>4(7/8)^2\varphi(1/2)>1\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:first}]
At \(q=0\) the relation space has one generator \(W\).
On sequences with \(q\ge1,\ \sigma\to\infty\) use
Lemma~\ref{lem:degreecut} and \(\|W\|_1=O(H)\) as above.
On any remaining subsequence we may pass to a further one where
\(\sigma\to s\in[7/8,\infty)\) is finite and \(a-A\to\delta\)
for a nearest even integer \(A\). By \eqref{eq:finite}, it suffices
to compare a fixed finite set of integer polynomials \(R\).
Lemma~\ref{lem:gap} excludes degrees at least two. For a linear
polynomial, \eqref{eq:scaled} gives
\begin{equation}\label{eq:linear}
 N_{s,\delta}(bY+c)
 =\mathbb E\sqrt{(b\delta+c)^2+2b^2s^2G^2}
 \ \ge\ \sqrt{(b\delta+c)^2+4b^2s^2/\pi}
\end{equation}
by convexity of the Euclidean norm, with equality for \(b\delta+c=0\).

If \(s>\sigma_*\), every nonzero slope costs more than one.
At \(\delta=1/2\) and \(s\ge7/8\) this also holds, since either
\(|b|\ge2\) or \(|b\delta+c|\ge1/2\).
At \(\delta=0,\ 7/8\le s<\sigma_*\), precisely the two polynomials
\(\pm Y\) have norm below one among nonzero integer polynomials.
Their endpoint magnitudes are \(A\), which is even. All remaining
linear polynomials have norm strictly above one, so the only
shortest odd relations are eventually \(\pm W\). The strict gaps
and the finite reduction justify all eventual comparisons.

For \eqref{eq:first}, the first part gives the required lower
bound for \(q_{\rm unit}\) by taking a subsequence, and
\(q_{\rm unit}\le q_{\rm odd}\). Fix \(7/8<s<\sigma_*\) and set
\(q_0=(n/(4s))^{2/3}\). Choose \(A\) to be a nearest even integer
to \(n/(4q_0)\), then \(q\) to be a nearest integer to \(n/(4A)\).
Thus \(q\sim q_0\) and \(|a-A|=O(n/q_0^2)=o(1)\).
Part 2 gives \(q_{\rm odd}(n)\le q\) for every sufficiently large
\(n\). Letting \(s\) increase to \(\sigma_*\) proves the upper bound.
\end{proof}

\section{Approximation error near full degree}\label{sec:profile}

The preceding theorem determines the shortest relation at its
first change. We now ask when a single relation gives the correct
approximation error. Define the normalized error
\[
 \Gamma_{n,q}=2\|W\|_1 E_{n,n-q-1}(\mathrm{AND}).
\]
It is at least one by \eqref{eq:individual}.
We obtain the following contrast at the same scale \(q\asymp n^{2/3}\).

\begin{theorem}[Error at the transition]\label{th:profile}
If \(q=o(n^{2/3})\), then \(\Gamma_{n,q}\to1\).
If \(\sigma\to s>0\) is finite and \(a-A\to\delta\) for even
integers \(A\), then \(\Gamma_{n,q}\) has a limit \(\Gamma(s,\delta)\).
The limit is a continuous function of \(s>0\) and \(\delta\),
of period two in \(\delta\). It satisfies
\begin{equation}\label{eq:gamma}
 \Gamma(s,0)=1,\qquad
 \Gamma(s,\delta)\ge
 \min\left\{3,\sqrt{1+\delta^2/(2s^2)}\right\}\quad (|\delta|\le1).
\end{equation}
In particular it equals one exactly at \(\delta\in2\Z\).
\end{theorem}

For example, take \(q=(16h)^2,\ A=14h\) and let \(h\) tend to
infinity. Both \(n=4Aq\) and \(n=(4A+2)q\) give \(s=7/8\).
In the first case the shortest relations have even endpoints
and the shortest odd relation gives the right error to first order.
In the second case the shortest relation has unit endpoint, yet
the ratio of the optimum to the strongest bound
\eqref{eq:individual} has limit at least \(\sqrt{57}/7>1.078\).
This follows from Theorems~\ref{th:first} and~\ref{th:profile}.
Appendix~\ref{app:finite} checks both families at \(h=1\).
In particular the two difficulties in Section~\ref{sec:endpoint}
are distinct even on growing grids.

\subsection{Successive parity constraints}
We use an elementary form of finite-dimensional duality:
for independent real coefficient vectors \(B_0,\ldots,B_k\),
\begin{equation}\label{eq:extension}
 \min_{\langle B_j,e\rangle=t_j\ (0\le j\le k)}\|e\|_\infty
 =\sup_{\lambda\ne0}
 \frac{|\sum_{j=0}^k\lambda_j t_j|}{\|\sum_{j=0}^k\lambda_j B_j\|_1}.
\end{equation}
Indeed extend the linear functional with the prescribed values from
their span to all coefficient vectors with the same norm, by the
Hahn--Banach theorem. A functional on \(\ell_1^{n+1}\) is represented
by an \(\ell_\infty\) vector. In particular one can change the value
on \(B_k\) by at most one while preserving the preceding values at
cost at most \(1/D_k\) in supremum norm, where
\[
 D_k=\inf_{\lambda_0,\ldots,\lambda_{k-1}\in\R}
       \left\|B_k+\sum_{j<k}\lambda_jB_j\right\|_1.
\]
This is enough to round to the nearest integer of either prescribed
parity.

For an even integer \(A\), use the following integral basis in
place of \(U_0,\ldots,U_q\).
\begin{equation}\label{eq:pairbasis}
 B_j=W(x-A)^j\quad(2j\le q),\qquad
 C_j=\frac{B_j}{1+z}=\frac{1+\tau}{2}B_j\quad(2j+1\le q).
\end{equation}
After division by \((1-z)^m\), the respective orders at \(-1\)
are \(q-2j\) and \(q-2j-1\), with first nonzero Taylor coefficient
\((-1)^j\). This proves unimodularity by triangularity.
For AND, \(B_0\) requires odd parity. All other rows require even
parity, since \(A\) is even and \(\deg C_j<n\).

Impose the \(B_j\) constraints first, in increasing order.
Lemma~\ref{lem:degreecut} bounds the corresponding distance below
by \(H(c\sigma\sqrt j)^j\). Next impose the \(C_j\) constraints
in increasing order. Projection by \((1-J)/2\) eliminates all \(B_j\)
and takes \(C_j\) to \(\tau B_j/2\). Thus the analogous distance is
at least \(\tfrac12\sqrt{4a-1}\,H(c\sigma\sqrt j)^j\).
We need \(q\le n/2\) here, which holds eventually in both regimes.

Let \(\gamma_{n,K}\) be \(\|W\|_1\) times the minimum
\(\|e\|_\infty\) subject only to the prescribed parities for
\(B_0,\ldots,B_K\), \(0\le 2K\le q\).
Lemma~\ref{lem:parities} and successive rounding give
\begin{equation}\label{eq:truncation}
 0\le\Gamma_{n,q}-\gamma_{n,K}\le
 \frac{\|W\|_1}{H}\left(
 \sum_{j>K}(c\sigma\sqrt j)^{-j}
 +\frac{2}{\sqrt{4a-1}}\sum_{j\ge0}(c\sigma\sqrt j)^{-j}\right),
\end{equation}
where the \(j=0\) term is one. We enlarged the finite sums.
Since \(\gamma_{n,0}=1\), this proves the first assertion of
Theorem~\ref{th:profile} when \(1\le q=o(n^{2/3})\). In fact
\[
 \Gamma_{n,q}=1+O(q^{3/2}/n+\sqrt{q/n}).
\]
The same conclusion holds for any Boolean profile with an odd
number of accepting inputs, since the parity paired with \(W\)
then equals one, by \(W\equiv(1+z)^n\bmod 2\). Each later
rounding step works with either parity. For \(q=0\) the single
row gives exact error \(2^{-n-1}\) for odd cardinality and zero
otherwise, in agreement with \cite{kv,wesonga}.

\subsection{The limiting error}
For \(s>0,\ \delta\in\R\), set
\begin{equation}\label{eq:finitegamma}
 \gamma_K(s,\delta)=
 \min_{\substack{t_0\in1+2\Z\\t_1,\ldots,t_K\in2\Z}}
 \ \sup_{0\ne R=\sum_{j=0}^K b_jY^j}
 \frac{|\sum_{j=0}^K b_jt_j|}{N_{s,\delta}(R)} .
\end{equation}
The coefficients \(b_j\) in this supremum are real.
By \eqref{eq:extension} and \eqref{eq:scaled},
\(\gamma_{n,K}\to\gamma_K(s,\delta)\) for each fixed \(K\).
Indeed, on the Euclidean unit sphere of coefficients the norms
converge uniformly to a positive continuous function. The choice
\(t=(1,0,\ldots,0)\) gives a bounded candidate, and testing the
monomials bounds every coordinate of a minimizing \(t\). This
also proves continuity of \(\gamma_K\) in the two parameters,
locally reducing the minimum to a finite one.

The numbers \(\gamma_K\) are nondecreasing in \(K\). The tails of
the first series in \eqref{eq:truncation} tend to zero uniformly
for \(\sigma\) bounded below, and the second term vanishes as
\(n\to\infty\). Consequently
\[
 \Gamma(s,\delta)=\lim_{K\to\infty}\gamma_K(s,\delta)
                 =\lim_{n\to\infty}\Gamma_{n,q}.
\]
Here every \(s,\delta\) can be realized by choosing integers
\(q\to\infty\), even \(A=s\sqrt q+O(1)\) and \(n\) nearest to
\(4q(A+\delta)\). The same tail bound gives locally uniform
convergence in \(s,\delta\) and hence continuity. Replacing \(A\)
by \(A+2\) gives the stated periodicity.

At \(\delta=0\) the functional \(R\mapsto R(0)\) has norm one
for \(N_{s,0}\), since the nonconstant Hermite terms have mean zero.
This gives \(\gamma_K(s,0)=1\) for all \(K\).
For \(|\delta|\le1\) consider \(K=1\).
The constant test gives a lower bound of three if \(|t_0|\ge3\).
Otherwise \(|t_1-\delta t_0|\ge|\delta|\). Choose signs in
\(R(Y)=1\pm u(Y-\delta)\), \(u\ge0\), to make the numerator at
least \(1+u|\delta|\). By Cauchy--Schwarz the denominator is at most
\(\sqrt{1+2s^2 u^2}\). Taking \(u=|\delta|/(2s^2)\) proves
\eqref{eq:gamma} and completes the proof of Theorem~\ref{th:profile}.

\section{An exponential separation and a degree formula}\label{sec:rates}

We next move from \(q\asymp n^{2/3}\) to degrees proportional to
\(n\). Here the cost of an odd endpoint can be exponential.
Write \(\lambda(n,m)\) for the least coefficient norm of a nonzero
integer polynomial of degree at most \(n\) divisible by \((1-z)^m\).
Let \(\lambda_{\rm odd}(n,m)\) impose in addition an odd constant
term. By reversal this is also the minimum with odd coefficient
at index \(n\).

\begin{theorem}[Linear degrees]\label{th:linear}
For \(m=d+1\) and \(7/10\le m/n\le105/116\), uniformly in \(n,m\),
\begin{align}
 \lambda_{\rm odd}(n,m)&\asymp (7^m/2^n)^{1/2},\label{eq:oddlinear}\\
 E_{n,d}(\mathrm{AND})&\asymp (2^n/7^m)^{1/2}.\label{eq:errlinear}
\end{align}
Throughout this interval \(\lambda_{\rm odd}(n,m)/\lambda(n,m)\)
is at least \(\exp(cn)\) for some \(c>0\) and all sufficiently
large \(n\). Explicitly,
\begin{equation}\label{eq:explicitsep}
 \lambda_{\rm odd}(120k,105k)/\lambda(120k,105k)>(5/4)^k
 \qquad(k\ge1).
\end{equation}
If \(T=(n\ln2+2\ln(1/\epsilon))/\ln7\) satisfies
\(7n/10\le T\le105n/116\), then
\[
 D_\epsilon(\mathrm{AND}_n/2)=T+O(1).
\]
\end{theorem}

The precision \(O(1)\) in the degree is additive.
The key is that the same complex evaluation gives a lower bound
on every odd relation and an explicit approximant.

\subsection{An evaluation that detects parity}
For a positive even integer \(A\), put \(b=4A-1\) and choose
\(\zeta=(1-i\sqrt b)/(1+i\sqrt b)\). Then \(x(\zeta)=A\) and
\(\tau(\zeta)=i\sqrt b\) in the notation of
Section~\ref{sec:transition}. Write
\[
 H_A(m,q)=|W(\zeta)|=(b/A)^{m/2}A^{-q/2},
 \qquad W=(1-z)^m(1+z)^q,\qquad n=m+q.
\]
\begin{lemma}\label{lem:complex}
For all \(m\ge1,\ q\ge0\),
\[
 \lambda_{\rm odd}(n,m)\ge H_A(m,q),\qquad
 E_{n,m-1}(\mathrm{AND})\le\frac{\sqrt{1+1/b}}{2H_A(m,q)} .
\]
\end{lemma}
\begin{proof}
Use the basis \(B_j,C_j\) in \eqref{eq:pairbasis}.
At \(\zeta\) all rows with \(j>0\) vanish.
For an integer relation \(V\),
\[
 V(\zeta)/W(\zeta)=u+v(1+i\sqrt b)/2,\qquad u,v\in\Z,
\]
where \(u\) is the coefficient on \(B_0\) and \(v\) that on \(C_0\)
(or zero if absent). An odd last coordinate means \(u\) is odd.
The displayed number then has modulus at least one, using its
imaginary part if \(v\ne0\). This proves the norm bound.

Conversely the real vector
\begin{equation}\label{eq:expliciterror}
 e_j=\operatorname{Re}\left((1+i/\sqrt b)\zeta^j/W(\zeta)\right),
 \qquad 0\le j\le n,
\end{equation}
pairs with \(V\) to give exactly \(u\). Thus it has all the
required parities for AND. Apply Lemma~\ref{lem:parities}.
The polynomial itself is obtained by interpolation as in its proof.
\end{proof}

For \eqref{eq:explicitsep} take \(A=2\) and the single block
\[
 V=(1-z)^{105}(1+z)^{13}(2+3z+2z^2).
\]
Direct expansion, or the recurrence in Appendix~\ref{app:finite},
gives
\[
 \|V\|_1=154\,333\,972\,910\,594\,063\,472\,272\,880
       <(4/5)(7^{105}/2^{120})^{1/2}.
\]
Use \(V^k\) for the unconstrained minimum, submultiplicativity
of the coefficient norm, and Lemma~\ref{lem:complex} for the odd
minimum. This proves the exponential separation without any
asymptotic estimate.

\subsection{Polynomials with a prescribed maximum}
We give a construction for every even \(A\).
For integers \(M\ge1,\ Q>2\) put
\[
 V_{M,Q,C}=(1-z)^M(1+z)^Q(x-C).
\]
The following two choices have odd endpoints, since \(C\) is odd.
Allow separate values of \(N\) in the two rows.
\begin{equation}\label{eq:blocks}
\begin{array}{c|ccc}
 &M&Q&C\\ \hline
 - & bN&N+2A&A-1\\
 + & b(N+2A)&N&A+1
\end{array}
\end{equation}
The ratios \(M/(M+Q)\) lie strictly on opposite sides of
\(t_A=b/(4A)\).

\begin{lemma}\label{lem:max}
For \(N=8A^2\) in both rows of \eqref{eq:blocks}, the circle
maximum of \(|V_{M,Q,C}|\) is \(H_A(M,Q)\). It occurs only at
\(\zeta,\overline\zeta\), and both maxima are nondegenerate.
At \(A=2\) the same holds with \(N=2\) in row \(-\) and \(N=11\)
in row \(+\).
\end{lemma}
\begin{proof}
As a function of \(x\ge1/4\) the modulus is
\[
 2^{M+Q}\big(1-1/(4x)\big)^{M/2}(4x)^{-Q/2}|x-C|.
\]
It vanishes at the two ends and at \(C\).
Logarithmic differentiation gives the two critical points
\[
 x=A,\qquad x'=\frac{(M+Q)C}{4(Q-2)A},
\]
one on each side of \(C\).
Indeed the numerator of the derivative of the logarithm after
clearing denominators is
\((M+Q-4Qx)(x-C)+2x(4x-1)\).
The value at \(A\) is \(H_A(M,Q)\).
When \(N=8A^2\), both rows give
\[
 |x'-C|\le\frac{(A+1)(4A+3)}{2(N-2)}\le\frac35 .
\]
To bound the remaining factor put \(p=1/(4A),\ r=Q/(M+Q)\).
For \(0<p,r<1\) write
\(D(r\Vert p)=r\ln(r/p)+(1-r)\ln((1-r)/(1-p))\).
The log ratio of the circle maximum of the factor without
\(x-C\) to its value at \(A\) is
\[
 \frac{M+Q}{2}D(r\Vert p)
 \le \frac{(M-bQ)^2}{2b(M+Q)}\le\frac{2A^2}{N}.
\]
Here \(D(r\Vert p)\le(r-p)^2/(p(1-p))\) follows from
\(\ln u\le u-1\). Thus the second maximum is strictly smaller.

For the two special blocks at \(A=2\), the other critical points
are \(5/8\) and \(29/6\), respectively. Substitution gives
\[
 \left(\frac{1-1/(4x')}{7/8}\right)^M
 (2/x')^Q (x'-C)^2
 <\begin{cases} 77/100 &(M,Q,C)=(14,6,1),\\
                 96/100 &(M,Q,C)=(105,11,3).
   \end{cases}
\]
All critical points are simple and \(dx/d\theta\ne0\) there,
which proves nondegeneracy.
\end{proof}

\begin{lemma}\label{lem:powers}
For either block \(V=V_{M,Q,C}\) in Lemma~\ref{lem:max},
with \(H_0=H_A(M,Q)\), we have
\(\|V^k\|_1=O_V(H_0^k)\) for \(k\ge1\).
\end{lemma}
\begin{proof}
On the circle remove the linear phase from \(V/H_0\) as in
Lemma~\ref{lem:fourier}, writing the result as \(F(\theta)\).
It is real up to a constant of modulus one, since \(x\) is real
on the circle. Near either maximum, with angular displacement \(u\),
we have \(|F|\le e^{-c u^2}\) and \(|F'|=O(|u|)\).
Off these neighborhoods \(|F|\le1-c'\) for some \(c'>0\).
Hence
\[
 \int_{-\pi}^{\pi}|F^k|^2=O(k^{-1/2}),\qquad
 \int_{-\pi}^{\pi}|(F^k)'|^2=O(k^{1/2}).
\]
The second bound follows by integrating \(O(k^2u^2e^{-c k u^2})\)
near each maximum. Parseval and Cauchy--Schwarz with weights
\(1+(j-k(M+Q)/2)^2/k\) prove the assertion as in
Lemma~\ref{lem:fourier}.
\end{proof}

\begin{theorem}[Intervals of linear degree]\label{th:intervals}
For each positive even \(A\) there is an open interval \(I_A\)
containing \(t_A=(4A-1)/(4A)\) such that, for \(m/n\) in any
compact subinterval and \(q=n-m\),
\begin{equation}\label{eq:intervals}
 \lambda_{\rm odd}(n,m)\asymp H_A(m,q),\qquad
 E_{n,m-1}(\mathrm{AND})\asymp H_A(m,q)^{-1},\qquad
 \lambda(n,m)\le e^{-c n}H_A(m,q)
\end{equation}
for sufficiently large \(n\). Constants may depend on the interval.
One can take \(I_A\) to contain the closed interval between the two
ratios of Lemma~\ref{lem:max}, including the special pair at \(A=2\).
\end{theorem}
\begin{proof}
First fix two blocks \(V_-,V_+\) as in the lemma.
Between their ratios express \((m,q)\) as a nonnegative real
combination of \((M_-,Q_-),(M_+,Q_+)\). Round both coefficients
down, leaving a pair of bounded nonnegative integers \(m',q'\).
Multiply the corresponding powers of \(V_-,V_+\) by
\((1-z)^{m'}(1+z)^{q'}\).
This gives a relation with odd endpoints. Its norm is
\(O(H_A(m,q))\) by Lemma~\ref{lem:powers} and multiplicativity
of \(H_A\) under addition of index pairs. Now use
\eqref{eq:individual} and Lemma~\ref{lem:complex}.

To remove the odd endpoint condition, replace each block \(V\)
by \(V^\ell(x-A)\), taking \(\ell\) sufficiently large and fixed.
This is a polynomial. Its maximum divided by \(H_0^\ell\)
tends to zero as \(\ell\to\infty\), since \(x-A\) vanishes at
both maxima and \(V(x-A)\) is bounded on the circle.
Choose both normalized maxima below \(1/2\).
Repeat the construction with these enlarged blocks. It uses
\(\Omega(n)\) factors and a bounded remainder. Thus the circle
maximum is exponentially smaller than \(H_A(m,q)\), and
Cauchy--Schwarz and Parseval convert it to a coefficient norm
at cost at most \(\sqrt{n+1}\).

Finally, the strict comparisons of the two maxima persist if
either \(N\) is decreased slightly to a positive rational number.
For rational parameters multiply \(M,Q\) and the exponent of
\(x-C\) by a common denominator. This preserves the locations
and ordering of the maxima and gives an integer polynomial with
odd endpoints. All exponents of \(1+z\) left after clearing the
denominator in \(x\) remain positive. Decreasing the two \(N\)'s
moves the ratios strictly outwards. This proves the open-interval
assertion.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:linear}]
Use the two special blocks at \(A=2\) in
Theorem~\ref{th:intervals}. Their ratios are \(7/10\) and \(105/116\).
Solving \((2^n/7^m)^{1/2}=\epsilon\) gives \(m=T\).
The estimates hold on a slightly larger interval, so rounding \(T\)
and adding or subtracting a sufficiently large constant brackets
the required degree, by monotonicity in \(d=m-1\).
\end{proof}

\subsection{The exponential rate at arbitrary linear degrees}

The preceding intervals are affine portions of a single convex
function. We give its variational characterization. This does
not require that a single relation give the exact error.
\begin{lemma}\label{lem:trans}
For \(m=d+1\) and \(0\le d<n\),
\[
 \frac12\le\lambda_{\rm odd}(n,m) E_{n,d}(\mathrm{AND})
       \le C(n+1)\log(n+2).
\]
\end{lemma}
\begin{proof}
The lower bound is \eqref{eq:individual}. The upper bound is a
case of Banaszczyk's inhomogeneous transference inequality for
the cube \cite{ban}. We give a direct Fourier proof on the
weight grid.

Put \(N=n+1,\ L=\lambda_{\rm odd}(n,m)\),
\(h=\lceil4\log_2(2N)\rceil,\ B=\lceil L/(2hN)\rceil\), and
\[
 K(u)=\left|B^{-1}\sum_{r=0}^{B-1}e^{2\pi i r u}\right|^{2h}.
\]
Write \(K(u)=\sum_j a_j e^{2\pi i j u}\). Its coefficients are nonnegative, symmetric and
nonincreasing for \(j\ge0\). Indeed the coefficients at \(h=1\)
are triangular, and convolution preserves these properties.
To see the latter, write each sequence as a nonnegative combination
of indicators of centered integer intervals and count the overlaps.

We claim that
\begin{equation}\label{eq:kernelcompare}
 \widehat{K^2}(j)\ge a_j/(40\sqrt h)
 \qquad(j\in\Z).
\end{equation}
For \(j,k\ge0\), \(a_{j-k}\ge\min(a_j,a_k)\ge a_ja_k/a_0\).
Summing against \(a_k\) gives
\(\widehat{K^2}(j)\ge a_j\int K^2/(2\int K)\) by Parseval,
with integrals over a period. We have \(\int K\le1/B\) by
comparison with \(h=1\). For \(|u|\le1/(8B\sqrt h)\), the real
part of the normalized sum is at least \(1-\pi^2/(32h)\).
Thus \(K^2\ge(1-\pi^2/32)^4>1/5\) there.
This gives \(\int K^2\ge1/(20B\sqrt h)\), proving the claim.

Choose \(\theta_0,\ldots,\theta_d\) independently and uniformly
in \([0,1]\), and write
\[
 X_j=\sum_{\ell=0}^d \theta_\ell\binom j\ell-\ind_{j=n}/2,\qquad
 Z=\prod_{j=0}^n K(X_j)^2 .
\]
Let \(Z_i\) be the same product with the factor at \(i\) replaced
by \(K(X_i)\). In the Fourier expansions of both expectations,
integration retains exactly the frequencies \(v\) with \(M(n,d)v=0\).
Each surviving frequency has \(\|v\|_1\le2hN(B-1)<L\), so
the target phase \((-1)^{v_n}\) is one. Thus all terms are
nonnegative, the constant term is positive and
\(\mathbb E Z_i\le40\sqrt h\,\mathbb E Z\) by
\eqref{eq:kernelcompare}.

If \(\dist{X_i}\ge1/B\), the geometric sum and
\(|\sin\pi u|\ge2\dist{u}\) give \(K(X_i)\le4^{-h}\).
If every choice of \(\theta\) has such an index, then
\(Z\le4^{-h}\sum_i Z_i\), impossible because
\(40N\sqrt h\,4^{-h}<1\). Some choice therefore gives
error at most \(1/B\le2hN/L\), as claimed.
\end{proof}

\begin{theorem}[Rate function]\label{th:rate}
There is a continuous strictly increasing convex function
\(\Phi\colon[0,1]\to[0,\ln2]\) with \(\Phi(0)=0,\ \Phi(1)=\ln2\)
such that whenever \(1\le m\le n,\ m/n\to t\),
\begin{equation}\label{eq:rate}
 \lim_{n\to\infty}\frac1n\ln\lambda_{\rm odd}(n,m)
 =\lim_{n\to\infty}-\frac1n\ln E_{n,m-1}(\mathrm{AND})=\Phi(t).
\end{equation}
For rational \(t=u/v\) its value is
\(\inf_{k\ge1}(kv)^{-1}\ln\lambda_{\rm odd}(kv,ku)\), with
\(\lambda_{\rm odd}(n,0)=1\).
On each interval \(I_A\) of Theorem~\ref{th:intervals},
\begin{equation}\label{eq:affine}
 \Phi(t)=\tfrac12\big(t\ln(4A-1)-\ln A\big).
\end{equation}
In particular \(\Phi\) has infinitely many affine intervals with
distinct slopes. For \(0<s<\ln2\) and
\(\epsilon=\exp(-ns+o(n))\),
\[
 \lim_{n\to\infty}\frac{D_\epsilon(\mathrm{AND}_n/2)}n=\Phi^{-1}(s).
\]
\end{theorem}
\begin{proof}
Let \(F(n,m)=\ln\lambda_{\rm odd}(n,m)\), including \(F(0,0)=0\).
Products of polynomials with odd constant term have odd constant
term, so \(F\) is subadditive under addition of pairs, and
\(0\le F(n,m)\le m\ln2\). Fekete's lemma on each rational ray
gives the formula for rational \(t\).
For \(n=kv+r,\ 0\le r<v\), the pair \((n,\lfloor nt\rfloor)\)
differs from \((kv,ku)\) by an admissible pair of size at most
\(v\). The difference from the next multiple in the other
direction is also admissible. Subadditivity bounds the discrepancy
on the two sides by \(v\ln2\), giving convergence for all \(n\)
at this rational \(t\).

The rational limits are nondecreasing by monotonicity in \(m\).
Concatenating pairs in any rational proportion proves convexity
on rational arguments, using common multiples of the denominators.
The bounded convex function extends continuously to the open
interval. Squeezing between rational slopes proves convergence
along arbitrary sequences in the interior.
At zero use \(F(n,m)\le m\ln2\). At one use Lemma~\ref{lem:complex}
with each even \(A\) and then let \(A\to\infty\). The resulting
lower bound tends to \(\ln2\). This proves continuity at the
endpoints and convergence there.

To see strict increase, let \(P\) be the degree-\((m-1)\)
polynomial of Lemma~\ref{lem:energy} below, normalized by \(P(0)=1\).
Pair it with a relation having odd constant term. With
\(R=(n!)^2/((n-m)!(n+m)!)\) the lemma gives
\(1\le\lambda_{\rm odd}(n,m)\sqrt{R/(1-R)}\).
Thus for \(0<t<1\), Stirling's formula gives
\[
 \Phi(t)\ge\tfrac12\big((1-t)\ln(1-t)+(1+t)\ln(1+t)\big)>0.
\]
Convexity and \(\Phi(0)=0\) now give strict increase.
Lemma~\ref{lem:trans} proves the equality of rates in
\eqref{eq:rate}, and Theorem~\ref{th:intervals} gives \eqref{eq:affine}.
The inverse statement follows by testing fixed slopes on either
side of \(\Phi^{-1}(s)\).
\end{proof}

There is a useful estimate for the gaps between the affine
intervals. Write \(h(t)=-t\ln t-(1-t)\ln(1-t)\). Then
\begin{equation}\label{eq:envelope}
 0\le\ln2-\tfrac12h(t)-\Phi(t)=O((1-t)^3)
                  \qquad(t\to1).
\end{equation}
Indeed \(\|W\|_1\le2^n/\sqrt{\binom nq}\), as shown in the proof of
Lemma~\ref{lem:fourier}. This gives the upper envelope for \(\Phi\).
Lemma~\ref{lem:complex} gives each line in \eqref{eq:affine} as
a global lower bound. For \(A\) nearest even to \(1/(4(1-t))\),
the difference between the envelope and that line is
\(\tfrac12D(1-t\Vert 1/(4A))=O((1-t)^3)\).
The cubic order is attained along a sequence. For \(N=8A^2\), the
left ratio in \eqref{eq:blocks} is \(t=t_A-t_A/(2N+1)\).
At this point \eqref{eq:affine} holds. The second derivative of
\(D(r\Vert 1/(4A))\) with respect to \(r\) is \(1/(r(1-r))\),
of order \(A\) between \(1/(4A)\) and \(1-t\). Taylor's theorem
therefore gives a gap of order \(A^{-3}\).

\begin{corollary}\label{cor:envelope}
For \(1\le q\le n/8\) and an absolute constant \(C\),
\[
 1\le\Gamma_{n,q}\le C\exp(Cq^3/n^2).
\]
Along some sequence with \(q/n\to0\) and \(q/n^{2/3}\to\infty\),
\(\ln\Gamma_{n,q}=\Omega(q^3/n^2)\).
\end{corollary}
\begin{proof}
The coefficient bound \(\|W\|_1=O(H)\) is uniform here.
Indeed the domination and Parseval argument of
Lemma~\ref{lem:fourier} for \(R=1\) uses only that \(q,m\)
are sufficiently large, and the bounded-\(q\) cases were handled
separately. Take \(A\) nearest even to \(a=n/(4q)\).
Lemma~\ref{lem:complex} bounds the ratio by \(O(H/H_A)\), and
\(\ln(H/H_A)=nD(q/n\Vert1/(4A))/2=O(q^3/n^2)\).
For the converse, fix a left ratio from the last paragraph with
\(A\) large. Along multiples with that ratio,
\(n^{-1}\ln\Gamma_{n,q}\) tends to the gap in \eqref{eq:envelope},
since \(\|W\|_1\ge H\) and \(\|W\|_1\le2^n/\sqrt{\binom nq}\).
For each such \(A\) choose a multiple large enough to retain at
least half the limiting gap and to ensure \(q^3/n^2\ge A\).
Now let \(A\to\infty\).
\end{proof}

The panels of Figure~\ref{fig:rate} illustrate how the affine
intervals compare with the global bounds.
\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(424,153)
\footnotesize
\put(24,143){\makebox(0,0)[l]{\textup{(a)}\quad Error rate \(\Phi(t)/\ln2\)}}
\put(247,143){\makebox(0,0)[l]{\textup{(b)}\quad Slopes \(\Phi'(t)\)}}
\thinlines
\put(24,22){\line(1,0){172}}
\put(24,22){\line(0,1){107}}
\put(24,20){\line(0,1){2}}
\put(24,12){\makebox(0,0)[]{0}}
\put(110,20){\line(0,1){2}}
\put(110,12){\makebox(0,0)[]{0.5}}
\put(144.4,20){\line(0,1){2}}
\put(144.4,12){\makebox(0,0)[]{0.7}}
\put(196,20){\line(0,1){2}}
\put(196,12){\makebox(0,0)[]{1}}
\put(22,22){\line(1,0){2}}
\put(19,22){\makebox(0,0)[r]{0}}
\put(22,75.5){\line(1,0){2}}
\put(19,75.5){\makebox(0,0)[r]{0.5}}
\put(22,129){\line(1,0){2}}
\put(19,129){\makebox(0,0)[r]{1}}
\put(206,22){\makebox(0,0)[]{$t$}}
\linethickness{0.52pt}
\qbezier(24,22)(84.2,47.82)(144.4,73.64)
\qbezier(179.69,104.45)(187.84,116.73)(196,129)
\qbezier(24,22)(30.87,22)(37.74,22.49)
\qbezier(37.74,22.49)(44.61,22.99)(51.47,23.98)
\qbezier(51.47,23.98)(58.34,24.97)(65.21,26.47)
\qbezier(65.21,26.47)(72.08,27.98)(78.95,30.02)
\qbezier(78.95,30.02)(85.82,32.06)(92.69,34.66)
\qbezier(92.69,34.66)(99.56,37.26)(106.42,40.47)
\qbezier(106.42,40.47)(147.06,75.96)(187.7,111.44)
\qbezier(187.7,111.44)(189.27,114.04)(190.84,116.98)
\qbezier(190.84,116.98)(191.7,118.59)(192.56,120.36)
\qbezier(192.56,120.36)(193.42,122.12)(194.28,124.14)
\qbezier(194.28,124.14)(194.71,125.16)(195.14,126.3)
\qbezier(195.14,126.3)(195.48,127.21)(195.83,128.34)
\qbezier(195.83,128.34)(195.91,128.61)(196,129)
\linethickness{1.8pt}
\qbezier(144.4,73.64)(162.04,89.04)(179.69,104.45)
\put(144.4,73.64){\circle*{3.4}}
\put(179.69,104.45){\circle*{3.4}}
\linethickness{0.4pt}
\put(247,22){\line(1,0){158}}
\put(247,22){\line(0,1){107}}
\put(270.7,20){\line(0,1){2}}
\put(270.7,12){\makebox(0,0)[]{2}}
\put(302.3,20){\line(0,1){2}}
\put(302.3,12){\makebox(0,0)[]{4}}
\put(333.9,20){\line(0,1){2}}
\put(333.9,12){\makebox(0,0)[]{6}}
\put(365.5,20){\line(0,1){2}}
\put(365.5,12){\makebox(0,0)[]{8}}
\put(397.1,20){\line(0,1){2}}
\put(397.1,12){\makebox(0,0)[]{10}}
\put(245,22){\line(1,0){2}}
\put(242,22){\makebox(0,0)[r]{0}}
\put(245,75.5){\line(1,0){2}}
\put(242,75.5){\makebox(0,0)[r]{1}}
\put(245,129){\line(1,0){2}}
\put(242,129){\makebox(0,0)[r]{2}}
\put(415,22){\makebox(0,0)[]{$a$}}
\linethickness{0.8pt}
\qbezier[3](247,22)(247.79,27.25)(248.58,31)
\qbezier[4](248.58,31)(250,37.69)(251.42,42.1)
\qbezier[4](251.42,42.1)(253.16,47.55)(254.9,51.39)
\qbezier[6](254.9,51.39)(258.85,59.95)(262.8,65.05)
\qbezier[6](262.8,65.05)(268.33,72.31)(273.86,76.95)
\qbezier[10](273.86,76.95)(284.13,85.51)(294.4,90.61)
\qbezier[14](294.4,90.61)(310.2,98.55)(326,103.44)
\qbezier[17](326,103.44)(345.75,109.66)(365.5,113.86)
\qbezier[16](365.5,113.86)(385.25,118.12)(405,121.34)
\linethickness{1.8pt}
\put(252.27,74.05){\line(1,0){28.49}}
\put(298.81,94.44){\line(1,0){7.19}}
\put(330.27,105.87){\line(1,0){7.42}}
\put(361.79,113.86){\line(1,0){7.54}}
\put(393.34,120){\line(1,0){7.61}}
\end{picture}
\caption{The thick segments give exact values. In (a) the thin
lines bound the rate by convexity, the factorial estimate and
the supporting line at \(7/8\). In (b) the horizontal variable is
\(a=1/(4(1-t))\). The dotted curve is the derivative of
\(\ln2-h(t)/2\). The five horizontal segments use
Theorem~\ref{th:intervals} with \(A=2,4,6,8,10\).}
\label{fig:rate}
\end{figure}

\section{Decoding a string from its moments}\label{sec:moments}

When the error is an inverse power of \(n\), the polynomial
factor in Lemma~\ref{lem:trans} can exceed the scale of interest.
We now count the different moment vectors of binary strings. A candidate
polynomial allows a decoder to recover the string from its moments
and a small set of error positions.

\subsection{One-sided decoding}

Let \(k\ge1\) and write
\[
 \mathcal{M}_d(c)=\left(\sum_{j=0}^{k-1} c_j\binom j\ell
                         \right)_{\ell=0}^d .
\]
These integers determine \(\sum_j c_j P(j-a)\) for every real
polynomial \(P\) of degree at most \(d\) and every integer \(a\).
This is the only use of polynomiality in the decoder.

\begin{theorem}[One-sided moments]\label{th:decode}
Suppose \(\beta\in\R\), \(\eta=\dist{\beta}>0\), and \(P\) is a
real polynomial of degree at most \(d\). Put
\(e_h=P(h)-\beta\ind_{h=0}\pmod1\), choosing representatives
in \([-1/2,1/2)\). If
\begin{equation}\label{eq:energy}
 \sum_{h=0}^{k-1}(k-h)e_h^2\le k\eta^2/16 ,
\end{equation}
then
\begin{equation}\label{eq:momentcount}
 \frac k4\le\log_2 |\mathcal{M}_d(\{0,1\}^k)|
 \le\sum_{\ell=0}^d\log_2\left(1+\binom{k}{\ell+1}\right).
\end{equation}
In particular it suffices that \(|e_h|\le\epsilon\) throughout
and \(k\le\eta^2/(16\epsilon^2)\).
\end{theorem}

\begin{proof}
Fix \(P\). At stage \(i\) the decoder knows \(\mathcal{M}_d(c)\) and
the true bits \(c_j\) for \(j<i\). It computes the following element
of \(\R/\Z\).
\[
 X_i=\sum_{j=0}^{k-1}c_jP(j-i)
       -\sum_{j<i}c_jP(j-i)-\frac12\sum_{h=0}^{k-1-i}e_h .
\]
The decoder obtains the first sum from the moments. The second removes all
negative arguments. No approximation hypothesis outside the given
grid is needed. Integer lifts disappear and
\begin{equation}\label{eq:decoder}
 X_i\equiv \beta c_i+Z_i\pmod1,\qquad
 Z_i=\sum_{j=i}^{k-1}(c_j-1/2)e_{j-i}.
\end{equation}
Predict the bit from the nearer of \(0\) and \(\beta\) on the circle,
breaking ties in favor of zero. A wrong prediction requires
\(|Z_i|\ge\eta/2\).

For a uniform binary string the centered coordinates are independent,
so \(\mathbb E Z_i^2=\frac14\sum_{h=0}^{k-1-i}e_h^2\). Thus the
expected number of wrong predictions, each made with the true
prefix, is at most
\[
 \frac4{\eta^2}\sum_i\mathbb E Z_i^2
   =\frac1{\eta^2}\sum_{h=0}^{k-1}(k-h)e_h^2\le k/16 .
\]
By Markov's inequality at least half of the strings have at most
\(k/8\) mistakes. For such
a string, supply the moments and the set of mistake positions.
At each indicated position flip the prediction. Induction recovers
every bit, since each stage then receives the correct prefix.

There are at most \(2^{kH_2(1/8)}\) possible sets, where
\(H_2(u)=-u\log_2 u-(1-u)\log_2(1-u)\). This follows by summing
the corresponding terms of \((u+(1-u))^k\) at \(u=1/8\).
Hence the logarithm of the number of moment vectors is at least
\(k(1-H_2(1/8))-1\), which exceeds \(k/4\) for \(k\ge5\).
For \(k\le4\) use the \(k+1\) values of the zeroth moment. Finally,
the \(\ell\)-th coordinate is between zero and
\(\sum_{j<k}\binom j\ell=\binom{k}{\ell+1}\). This proves
\eqref{eq:momentcount}. The uniform sufficient condition follows from
\(k(k+1)/2\le k^2\).
\end{proof}

\begin{corollary}[An exposed value]\label{cor:exposed}
Suppose a real target sequence on an integer interval has a value
that differs by distance \(\eta>0\) modulo one from the common value
at the next \(L-1\) points in one direction. If
\(0<\epsilon<\eta/2\), every polynomial approximating that sequence
modulo one to error \(\epsilon\) has degree
\[
 d=\Omega\left(\sqrt{\frac{K}{\log(2+K)}}\right),\qquad
 K=\min\{L,(\eta/\epsilon)^2\},
\]
provided \(L\ge2\). The implicit constant is absolute.
\end{corollary}
\begin{proof}
Reverse or translate the grid and subtract the common value.
A constant polynomial cannot work at the first two points, so we may
assume \(K\ge32\). Set \(k=\min\{L,\lfloor\eta^2/(16\epsilon^2)\rfloor\}\).
Then \(k\ge K/32\). Since
\(1+\binom{k}{\ell+1}\le(k+1)^{\ell+1}\), \eqref{eq:momentcount}
gives \(k/4\le(d+1)(d+2)\log_2(k+1)/2\).
\end{proof}

In particular either side of a single exceptional weight may be
used. For a threshold, take the last point on one side of the jump
and the longer constant run on the other side. This gives a grid of
length at least \((n+1)/2\) for every nonconstant threshold and every
single-weight indicator on \(\{0,\ldots,n\}\).

\subsection{Two-sided decoding and rank over the binary field}
For a Boolean profile \(f\colon\{0,\ldots,n\}\to\{0,1\}\), choose
nonnegative integers \(a_i,b_j\) with \(a_i+b_j\le n\). When the
matrix \(f(a_i+b_j)\) has high rank over \(\mathbb F_2\), we can
use a larger alphabet. The following estimate keeps the dependence
on the rank and error explicit.

\begin{theorem}[Translated profiles]\label{th:hankel}
Suppose \(f(a_i+b_j)\) has rank \(r\ge1\) over \(\mathbb F_2\),
and \(\dist{P(h)-f(h)/2}\le\epsilon\) for \(0\le h\le n\), where
\(P\) has degree at most \(d\le n\). For every integer \(L\ge2\),
\begin{equation}\label{eq:hankel}
 r\log_2\frac{L}{32(1+\epsilon L\sqrt r)}-1
 \le\sum_{\ell=0}^d
       \log_2\left(1+(L-1)\binom{n+1}{\ell+1}\right).
\end{equation}
In particular, for \(0<\epsilon\le 1/(256\sqrt r)\) and
\(T=\sqrt{r\log(1/(\epsilon\sqrt r))}\),
\begin{equation}\label{eq:rankbound}
 d+1=\Omega\left(\min\left\{r,\
 \frac{T}{\sqrt{\log(2+(n+1)/T)}}\right\}\right).
\end{equation}
\end{theorem}

\begin{proof}
Retain an invertible \(r\)-by-\(r\) submatrix \(F\) over
\(\mathbb F_2\). Its column indices \(b_j\) are distinct.
Write \(P(a_i+b_j)=F_{ij}/2+m_{ij}+e_{ij}\), with \(m_{ij}\) integral
and \(|e_{ij}|\le\epsilon\). For \(c\in\{0,\ldots,L-1\}^r\), record
\[
 Y_\ell=\sum_j c_j\binom{b_j}{\ell}\quad(0\le\ell\le d),
 \qquad
 R_i=\left\lfloor 2\sum_j(c_j-(L-1)/2)e_{ij}+1/2\right\rfloor .
\]
The combined record is injective. If \(v=c-c'\ne0\) is a collision,
divide by the largest power \(h\) of two dividing every coordinate
of \(v\) and write \(u=v/h\). Then the moments of \(u\) vanish,
so \(\sum_j u_jP(a_i+b_j)=0\) in every row.
On the other hand \(|\sum_j u_j e_{ij}|<1/(2h)\).
The integrality of the lifts forces \(Fu=0\) modulo two, contradicting
the presence of an odd coordinate of \(u\).

For uniform \(c\), independence and the variance bound \(L^2/12\)
give \(\mathbb E|R_i|\le 1/2+\epsilon L\sqrt{r/3}\).
Put \(D=1+\epsilon L\sqrt r\). At least half of the inputs have
\(\sum_i|R_i|\le2rD\). Counting signs and absolute values gives at most
\[
 2^r\binom{r+\lfloor2rD\rfloor}{r}
 \le (2e(1+2D))^r\le (32D)^r
\]
rounded vectors on this set. Counting the moments as in
Theorem~\ref{th:decode} gives \eqref{eq:hankel}.

Take \(L=\lceil1/(\epsilon\sqrt r)\rceil\). Then \(D\le3\).
The logarithm on the left of \eqref{eq:hankel} is bounded below
by a positive constant times \(\log L\) for \(L\ge256\).
Put \(p=d+1,\ N=n+1\). Since \(j\ln(eN/j)\) is increasing
for \(1\le j\le N\), the right side is at most
\(p\log_2 L+p^2\log_2(eN/p)\).
Hence either \(p=\Omega(r)\) or \(p^2\ln(eN/p)=\Omega(T^2)\).
To invert the latter bound, let \(U=\min(T,N)\) and
\(H=\ln(2+N/U)\). The function \(x^2\ln(eN/x)\) is increasing
up to \(N\), and at \(x=\eta U/\sqrt H\) its value is
\(O(\eta^2(1+\ln(1/\eta))U^2)\) for \(0<\eta<1/2\).
Taking \(\eta\) small gives \(p=\Omega(U/\sqrt H)\).
Since \(r\le N\), this proves \eqref{eq:rankbound}.
\end{proof}

For \(f(h)=\ind_{h\ge w}\) or \(f(h)=\ind_{h=w}\) take
\(r=1+\min(w,n-w)\), \(a_i=w-i,\ b_j=j\) for \(0\le i,j<r\).
The matrix is unit upper triangular or the identity. Thus for
\(w=\Theta(n)\) and \(n-w=\Theta(n)\), every fixed \(\delta>0\)
and \(\epsilon\le n^{-1/2-\delta}\) give
\[
 d=\Omega_\delta\left(
 \min\left\{n,\sqrt{\frac{n\log(1/\epsilon)}
                    {\log(2+n/\log(1/\epsilon))}}\right\}\right).
\]
For comparison, \cite[Theorem~28]{kv} treats the majority profile
at errors of the form \(2^{-\Omega(\log^{a+1} n)}\) for fixed
\(a\ge0\). The estimate above gives an explicit sufficient accuracy
and applies to each stated interior weight.

For AND, \(w=n\), and the displayed choice gives only \(r=1\).
Indeed every such fully defined translate matrix for AND has rank
at most one, since \(a_i+b_j=n\) can occur only at the maximum
row and column indices. This is why we used one-sided decoding
at the endpoint.

\section{Upper bounds by one-sided interpolation and congruences}
\label{sec:upper}

\subsection{An arbitrary target on the grid}
For an ordinary real approximation, a polynomial that interpolates
a value at one end of an interval can grow rapidly outside the
interval. We can allow this growth when working modulo one. At each
step we correct only the current residue, using a coefficient of
absolute value at most \(1/2\).

\begin{lemma}[Discrete endpoint energy]\label{lem:energy}
Let \(0\le s\le n\), and set
\[
 R_s=\prod_{j=0}^s\frac{n-j}{n+1+j},\qquad R_{-1}=1.
\]
There exists a polynomial \(A\) of degree at most \(s\) with
\(A(0)=1\) and \(\sum_{j=1}^n A(j)^2=R_s/(1-R_s)\).
This is the minimum possible sum.
\end{lemma}
\begin{proof}
Use the inner product of functions on \(\{0,\ldots,n\}\) given by
summing their products. Write \(\Delta g(x)=g(x+1)-g(x)\) and
\(\nabla g(x)=g(x)-g(x-1)\). For \(0\le j\le n\) put
\[
 C_j(x)=\binom{x}{j}\binom{x-n-1}{j},\qquad p_j(x)=\Delta^j C_j(x),
\]
with binomial coefficients interpreted as polynomials. Shifting
the finite sums gives
\[
 \langle p_j,g\rangle =
 \sum_{y=j}^n \binom yj\binom{n+j-y}{j}\nabla^j g(y).
\]
Indeed \(C_j\) vanishes at \(0,\ldots,j-1\) and \(n+1,\ldots,n+j\).
Thus \(p_j\) has degree \(j\) and is orthogonal to lower degrees.
Its leading term gives \(\nabla^j p_j=\binom{2j}{j}\).
Consequently
\[
 p_j(0)=(-1)^j\binom nj,\qquad
 \|p_j\|_2^2=\binom{2j}{j}\binom{n+j+1}{2j+1},
\]
where the last binomial counts subsets by their middle element.
On the degree-\(s\) subspace the squared norm of evaluation at
zero is
\[
 K_s=\sum_{j=0}^s\frac{p_j(0)^2}{\|p_j\|_2^2}
     =\sum_{j=0}^s(R_{j-1}-R_j)=1-R_s .
\]
The second equality follows by factorial cancellation.
Cauchy--Schwarz gives squared norm at least \(1/K_s\) for \(A(0)=1\),
with equality at \(A(x)=K_s^{-1}\sum_{j=0}^s p_j(0)p_j(x)/\|p_j\|_2^2\).
Remove the term at zero.
\end{proof}

\begin{theorem}[One-sided interpolation]\label{th:universal}
For any real profile \(g(0),\ldots,g(n)\) and \(0<\epsilon<1/2\)
there is a real polynomial \(P\) with
\(\dist{P(k)-g(k)}\le\epsilon\) at every grid point and
\[
 \deg P\le\min\left\{n,\,2\left\lceil
 \sqrt{2n\ln(1+1/(2\epsilon))}\right\rceil\right\}.
\]
\end{theorem}
\begin{proof}
Use exact interpolation if the displayed ceiling \(s\) satisfies
\(2s\ge n\). Otherwise
\[
 \ln(1/R_s)=\sum_{j=0}^s\ln\left(1+\frac{2j+1}{n-j}\right)
 \ge \frac{(s+1)^2}{n+s+1}\ge\ln(1+1/(2\epsilon)).
\]
Take \(A\) from Lemma~\ref{lem:energy}. The squared polynomial
\(K=A^2\) has \(K(0)=1\) and \(\sum_{h=1}^n |K(h)|\le2\epsilon\).
Set \(P_{n+1}=0\). In the order \(i=n,n-1,\ldots,0\), let \(c_i\)
be the representative of \(g(i)-P_{i+1}(i)\) modulo one in
\([-1/2,1/2)\), and put
\[
 P_i(x)=P_{i+1}(x)+c_i K(x-i).
\]
At stage \(i\) we have \(P_i(i)\equiv g(i)\pmod1\).
Subsequent changes at \(i\) add up in absolute value to at most
\(\frac12\sum_{h=1}^i |K(h)|\le\epsilon\). Each translate has
degree at most \(2s\). Hence \(P=P_0\) works simultaneously.
\end{proof}

Squaring in the construction converts a bound on the sum of squares
to one on the sum of absolute perturbations. No bound on \(K\) at
negative arguments is required. The coefficients can grow during
the recursion, so this result does not give a bounded integer lift.

\subsection{A sparse set of exceptional weights}
The congruence test below follows the construction for single-weight
indicators in \cite[Lemma~24]{bhlr}. We use prime-power denominators
for the weights. For the general periodic lifting principle see
\cite[Lemma~9]{om}.

\begin{proposition}\label{prop:prime}
Suppose \(S\subseteq\{0,\ldots,n\}\) has \(s\ge1\) elements,
\(0<\beta\le1/2\), and \(0<\epsilon\le\beta/4\).
The profile \(g(h)=\beta\ind_{h\in S}\) has
\begin{equation}\label{eq:prime}
 D_\epsilon(g)\le e(M-1),\quad
 M=64\left\lceil s(\beta/\epsilon)\log_2(n+1)\right\rceil,
 \quad e=\left\lceil 2+\frac{2\ln(1/\epsilon)}{\ln M}\right\rceil.
\end{equation}
\end{proposition}
\begin{proof}
Take the primes \(\mathcal P\) in \((\sqrt M,M]\). Then
\(m=|\mathcal P|\ge M/(4\log_2 M)\). Indeed
\(2^M/(M+1)\le\binom{M}{M/2}\le M^{\pi(M)}\), where \(\pi(M)\)
counts primes. Each prime power up to \(M\) contributes at most one
to the corresponding valuation of the binomial coefficient.
Subtract \(\sqrt M\) from the resulting lower bound on \(\pi(M)\)
and use \(\sqrt M\log_2 M\le M/2\) and
\(\log_2(M+1)\le M/4\) for \(M\ge256\).

Give weight \(\beta/m\) to each test
\(f_p(h)=\ind_{\exists\,w\in S:\ p\mid h-w}\). Each test is counted just
once even if several residues of \(S\) coincide. Their weighted
sum is \(\beta\) on \(S\). Elsewhere the successful primes divide
the nonzero integer \(\prod_{w\in S}(h-w)\), of magnitude at most
\(n^s\). Thus there are at most \(2s\log_2 n/\log_2 M\) successes,
with total weight at most \(8s\beta\log_2 n/M\le\epsilon/8\).
Round the weight for \(p\) to a multiple of \(p^{-e}\).
This changes the sum at any point by at most
\(m/(2M^{e/2})\le\epsilon/2\).

For any \(p\)-periodic integer sequence \(f\), on the image of
\(\Delta\) the operator \(\Delta^{p-1}\) takes values in \(p\) times
that image. This follows from \((1+\Delta)^p f=f\) and
\(p\mid\binom pj\) for \(1\le j<p\). Hence
\(\Delta^{1+e(p-1)} f\) and all higher differences are divisible by
\(p^e\). The binomial expansion
\(f(h)=\sum_{j=0}^h\binom hj(\Delta^j f)(0)\)
shows that \(f(h)/p^e\) agrees modulo one with a polynomial of
degree at most \(e(p-1)\). Apply this to each rounded summand.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:layers}]
When \(S\) is a singleton and \(\beta=1/2\), we have \(e\le4\)
in \eqref{eq:prime}. This gives the first upper bound for
\(\epsilon\le1/8\). For \(1/8<\epsilon<1/4\) use the construction
at \(1/8\). Theorem~\ref{th:universal} and interpolation give the
other upper bounds. Apply Corollary~\ref{cor:exposed} to the longer
side of the exceptional weight with \(\eta=1/2\).
Taking logarithms gives the claimed limit.
\end{proof}

\section{A unit endpoint at higher accuracy}\label{sec:high}

Let \(\lambda_1(n,m)\) be the least coefficient norm of an integer
polynomial \(V\) of degree at most \(n\) divisible by \((1-z)^m\)
with constant coefficient \(1\). We write the endpoint at zero
throughout this section. By reversal the same bounds hold at \(n\).

\begin{lemma}\label{lem:unit}
For \(1\le m\le n\),
\[
 \ln\lambda_1(n,m)
 \le C\left(\ln(n+1)+\frac{m^2}{n}
                       \ln^2\!\left(2+\frac nm\right)\right)
\]
with an absolute constant \(C\).
\end{lemma}
\begin{proof}
A basic block is provided by the same moment collision used for
the endpoint lower bound in \cite{kv}. For every integer \(h\ge1\)
there exists an integer polynomial \(B_h\) with constant term
one, order at least \(h\) at one, degree at most \(C_0h^2\ln(2h)\)
and coefficients in \(\{-1,0,1\}\). Indeed take
\(L=\lceil 64h^2\ln(2h)\rceil\). The zeroth through \((h-1)\)-st
binomial moments of a binary string of length \(L\) take at most
\((L+1)^{h(h+1)/2}<2^L\) values in total. Here
\(\ln(L+1)\le10\ln(2h)\). Subtract two strings with the same
moments, remove initial zero coefficients and choose the sign.
In particular \(\ln\|B_h\|_1=O(\ln(2h))\).

Put \(R=n/m\). For bounded \(R\) use \(V=(1-z)^m\).
For \(R\) larger than an absolute threshold, take
\[
 h=\min\left\{m,\left\lfloor
       \frac{R}{4C_0\ln(2R)}\right\rfloor\right\},
 \qquad u=\lceil m/h\rceil .
\]
Then \(u\le2m/h\) and \(B_h^u\) has degree at most
\(2C_0mh\ln(2h)\le n\). It has constant term one and order
at least \(m\). Its log norm is at most \(O(u\ln(2h))\) by
submultiplicativity. When \(h=m\) this is \(O(\ln(n+1))\).
Otherwise it is \(O((m/R)\ln^2(2R))\).
\end{proof}

\begin{corollary}\label{cor:high}
Write \(s=\ln(1/\epsilon)\). For \(s\ge C_1\ln(n+1)\), with
\(C_1\) a sufficiently large absolute constant, the symmetric torus
degree of \(\mathrm{AND}_n\) is at least
\[
 c\min\left\{n,\frac{\sqrt{ns}}{\ln(2+n/s)}\right\}.
\]
The same assertion holds for every single-weight indicator.
\end{corollary}
\begin{proof}
First suppose \(s\le n\), and put
\(m=\lfloor c_0\sqrt{ns}/\ln(2+n/s)\rfloor\) for a sufficiently
small fixed \(c_0>0\). If \(m\ge1\), then
\(\ln(2+n/m)=O(\ln(2+n/s)+\ln(1/c_0))\).
Thus Lemma~\ref{lem:unit} gives
\(\ln\lambda_1(n,m)\le s/2\) by first choosing \(c_0\) small
and then \(C_1\) large. A degree below \(m\) would give
\[
 \frac12\le\epsilon\lambda_1(n,m)\le e^{-s/2}<\frac12
\]
by pairing an approximant with the coefficients of \(V\).
The left inequality holds because the constant coefficient is one,
all other target values vanish and integer lifts contribute integers.
For \(s>n\) use monotonicity at \(s=n\). Bounded \(n\) and \(m=0\)
are covered by decreasing \(c\), since a constant cannot suffice.
For an exceptional weight \(w\) use a one-sided grid of length at
least \(1+n/2\) starting at \(w\).
\end{proof}

\subsection{A product bound and the rate near zero}
A different construction saves one logarithm when \(m\ge n^{2/3}\).
We use the Vandermonde argument of Bell, Borwein and Richmond
\cite{bbr} with consecutive exponents and keep track of the
degree of the product.
\begin{proposition}\label{prop:vandermonde}
For \(n^{2/3}\le m\le n\),
\[
 \ln\lambda_1(n,m)\le
 C\left(\ln(n+1)+\frac{m^2}{n}\ln(2+n/m)\right).
\]
Consequently if \(s=\ln(1/\epsilon)\ge C_2 n^{1/3}\ln(n+1)\)
for a sufficiently large absolute \(C_2\), every single layer has
\[
 D_\epsilon(\Delta_w/2)=\Omega\left(\min\left\{n,
        \sqrt{\frac{ns}{\ln(2+n/s)}}\right\}\right).
\]
The rate function of Theorem~\ref{th:rate} satisfies
\begin{equation}\label{eq:origin}
 \tfrac12 t^2\le\Phi(t)\le (1/3+o(1))t^2\ln(1/t)\qquad(t\downarrow0).
\end{equation}
\end{proposition}
\begin{proof}
For \(D\ge2\), set \(h=D(D-1)/2\) and
\[
 F_D(z)=\prod_{j=1}^{D-1}(1-z^j)^{D-j}.
\]
This polynomial has constant term one, order \(h\) at one and
degree \(h(D+1)/3\). On the circle its modulus equals that of the
Vandermonde determinant at \(1,z,\ldots,z^{D-1}\).
Hadamard's inequality gives \(|F_D(z)|\le D^{D/2}\).

If \(m>n/2\) take \((1-z)^m\). Otherwise put \(D=\lfloor n/m\rfloor\).
Then \(2\le D\le\sqrt m\), so \(u=\lceil m/h\rceil\le2m/h\).
The degree of \(F_D^u\) is at most \(2m(D+1)/3\le n\).
By Parseval and Cauchy--Schwarz,
\(\|F_D^u\|_1\le\sqrt{n+1}\,D^{uD/2}\), giving the claimed norm bound.
For \(s\le n\) use \(m=\lfloor c_0\sqrt{ns/\ln(2+n/s)}\rfloor\)
as in Corollary~\ref{cor:high}. It is at least \(n^{2/3}\) by
taking \(C_2\) large after choosing \(c_0\) small.
For \(s>n\) and for other layers the same monotonicity and
restriction arguments apply.

For the rate bound first fix small \(t>0\) and take
\(D=\lceil 3/t\rceil-2\), so \(t(D+1)<3\).
As \(n\to\infty,\ m/n\to t\), the same power with
\(u=\lceil m/h\rceil\) eventually has degree at most \(n\).
This gives \(\Phi(t)\le t\ln D/(D-1)\).
The lower bound follows from the factorial estimate in
Theorem~\ref{th:rate}, whose right side has second derivative
\(1/(1-t^2)\ge1\).
\end{proof}

\section{Precision of a single product}\label{sec:products}

We now compare the two representations in Theorem~\ref{th:locations}.
Let \(S\subseteq\{0,\ldots,n\}\) be nonempty, \(s=|S|\), and set
\[
 R=1+\min\{\max S,n-\min S\}.
\]
Thus \(R\) is the length of the shorter initial or final interval
containing all of \(S\). Throughout this section the profile is
\(g(h)=\beta\ind_{h\in S}\), with \(0<\beta\le1/2\) and
\(0<\epsilon\le\beta/4\).

\begin{definition}
Let \(B_\epsilon(n,S,\beta)\) be the least nonnegative integer \(b\)
such that there are real local factors \(v_i(0),v_i(1)\) with
\begin{equation}\label{eq:product}
 Z(x)=\prod_{i=1}^n v_i(x_i),\qquad
 2^b Z(x)\in\Z,\qquad \dist{Z(x)-g(|x|)}\le\epsilon
 \quad(x\in\{0,1\}^n).
\end{equation}
\end{definition}

Only the denominator of the whole product is charged. The local
factors may differ. Their magnitudes, the magnitudes of the integral
corrections and evaluation time are unrestricted. We write \(B\)
for this minimum when the parameters are clear.

\begin{theorem}[Location bounds]\label{th:cost}
There are absolute constants \(c,C>0\) such that
\begin{align}
 B&\ge c\min\{R/s,(\beta/\epsilon)^2\},\label{eq:plow}\\
 B&\le R\lceil\log_2(4/\epsilon)\rceil,\label{eq:phigh}\\
 B&\le C(d+1)\big(\log(1/\epsilon)+d\log(n+1)\big),
 \quad d=D_{\epsilon/2}(g).\label{eq:pack}
\end{align}
\end{theorem}

\begin{proof}[Proof of \eqref{eq:plow}]
Every feasible product has \(b\ge1\) since \(S\ne\varnothing\).
This suffices for \(R=1\). Otherwise, for each coordinate both
values occur on accepted inputs. Thus all local factors are nonzero.
Write \(\nu\) for the exponent of two in a nonzero rational.
The ratios \(r_i=v_i(1)/v_i(0)\) are rational, being ratios of
nonzero dyadic outputs.

At least half of the \(\nu(r_i)\) have the same weak sign.
If at least half are nonnegative, start with a string \(x^0\) of
weight \(w=\max S\) and put as many of its ones as possible on
those coordinates. Flip these ones to zeros in any fixed order.
If at least half are nonpositive, we may instead start at \(w=\min S\)
and flip zeros to ones on those coordinates. In both cases we obtain
a path \(x^0,x^1,\ldots,x^m\), on which each step flips a fresh
coordinate, such that
\[
 m\ge (R-1)/2,\qquad |x^j|=w+\sigma j,\qquad
 \nu(Z(x^j))\le\nu(Z(x^0)),\qquad \sigma\in\{-1,1\}.
\]
Choose indices \(0=h_0<h_1<\cdots<h_{u-1}\le m\) such that
\(w+\sigma(h_j-h_i)\notin S\) whenever \(j>i\). Greedily select the
least available index, deleting it and the later indices at the
at most \(s-1\) forbidden distances. Thus \(u\ge(m+1)/s\).

For \(1\le k\le u\) encode \(c\in\{0,1\}^k\) by
\[
 Y(c)=\sum_{j<k} c_j Z(x^{h_j})\pmod1 .
\]
There are at most \(2^b\) messages. At step \(i\), let \(x^{i,j}\)
be obtained from \(x^0\) using just the flips after step \(h_i\)
through step \(h_j\), for \(j\ge i\). Then
\[
 Z(x^{i,j})=\frac{Z(x^0)}{Z(x^{h_i})}Z(x^{h_j}).
\]
Given \(Y(c)\) and \(c_0,\ldots,c_{i-1}\), the residue of
\(\sum_{j\ge i}c_jZ(x^{i,j})\) is uniquely determined. Indeed two
compatible strings have original tail sums differing by an integer.
After multiplication by the displayed ratio, this difference is
dyadic by the product identity and has nonnegative valuation if
nonzero. It is therefore integral. In particular the argument does not require a well-defined
operation of division in the circle group.

On row \(i\) the target values are \(\beta\) at \(j=i\) and zero
for \(j>i\). Apply the decoding argument of Theorem~\ref{th:decode}
with row-dependent errors \(e_{ij}\) in place of \(e_{j-i}\).
The same second moment is bounded by \((k-i)\epsilon^2/4\).
Choosing \(k=\min\{u,\lfloor\beta^2/(16\epsilon^2)\rfloor\}\)
gives \(b\ge k/4\) for \(k\ge5\). For smaller \(k\), use \(b\ge1\).
Since \(u\ge R/(2s)\), this proves \eqref{eq:plow}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:phigh}]
After reversing the inputs if necessary, \(\max S=R-1\).
Put \(p=\lceil\log_2(4/\epsilon)\rceil\), \(L=2^p\), and let \(a\)
be a nearest integer to \(L\beta\). At weight \(h\) take
\[
 Z(h)=\frac{a}{L}\sum_{w\in S}L^{h-w}.
\]
This is one product, since the sum is a constant times \(L^h\).
Terms with \(w<h\) are integers. The term with \(w=h\), if present,
is within \(1/(2L)\) of \(\beta\). Terms with \(w>h\) contribute
at most \(1/(2(L-1))\) since \(a/L\le1/2\). This suffices, and
\(L^R Z\) is integral.
\end{proof}

\begin{proof}[Proof of \eqref{eq:pack}]
Write an approximant of degree \(d\) and error \(\epsilon/2\)
as \(P(h)=\sum_{j=0}^d\theta_j\binom hj\).
Choose \(L=2^p\) with
\[
 p=\left\lceil\log_2\left(\frac2\epsilon\sum_{j=0}^d
                    \binom nj\right)\right\rceil,\qquad
 a=\sum_{j=0}^d\lfloor L\{\theta_j\}\rfloor L^{d-j}.
\]
Here \(\{x\}\) denotes fractional part.
For \(j\le d\), \(aL^j/L^{d+1}\) agrees with \(\theta_j\)
in the first fractional base-\(L\) digit, and for \(j>d\)
it is integral. The product
\[
 Z(h)=a(1+L)^h/L^{d+1}
\]
therefore differs from \(P(h)\) modulo one by at most
\(L^{-1}\sum_{j=0}^d\binom nj\le\epsilon/2\).
The precision is at most \((d+1)p\), and
\(\sum_{j=0}^d\binom nj\le(n+1)^d\), by recording the selected
indices in order and padding with zeros.
\end{proof}

\subsection{A single layer at the dyadic error scale}\label{sec:layer}
A two-block restriction gives a sharper estimate for an interior
weight. It fixes the order even at the transition for these layers.

\begin{proposition}\label{prop:one}
Let \(S=\{w\}\), \(R=1+\min(w,n-w)\), \(Q=2^q\) with integer \(q\ge2\), and take
\(\beta=1/Q,\ \epsilon=1/Q^2\). Then
\[
 B\le Rq,\qquad
 B=\Omega(\min(R,Q^2)q).
\]
More precisely \(B=Rq\) if \(Q\ge2R\), and
\(B=(1+o(1))Rq\) whenever \(R\to\infty\) with \(R=o(Q^2)\).
\end{proposition}
\begin{proof}
Reverse the coordinates so \(w=R-1\le n/2\).
The product \(Q^{h-w-1}\) gives the upper bound at weight \(h\).
Split the coordinates into sets of sizes \(w\) and \(n-w\).
Choose one row configuration of each weight \(i\) and one column
configuration of each weight \(w-j\), for \(0\le i,j<R\).
The restricted product is a rank-one matrix, and adding an integral
matrix gives \(F\) within \(1/Q^2\) entrywise of \(I_R/Q\).

Every minor of \(F\) is in \(2^{-b}\Z\), by expanding in columns
and observing that two columns of the product give zero.
Normalize the rows to diagonal one and call the result \(A\).
The off-diagonal magnitudes are at most \(1/(Q-1)\). Writing
\(\Pi\) for orthogonal projection onto the column space, we get
\(R=|\operatorname{tr}(\Pi A)|\le\sqrt{\rank A}\,\|A\|_{\rm F}\),
the trace estimate for perturbed identities \cite{alon}. Thus
\begin{equation}\label{eq:minor}
 \rank F\ge\frac{R}{1+(R-1)/(Q-1)^2},
 \qquad b\ge j q-\frac j2\log_2(1+2/Q+j/Q^2)
 \quad(1\le j\le\rank F).
\end{equation}
The second inequality follows from Hadamard's bound on a nonzero
\(j\)-rowed minor and the spacing just proved.
Restricting to the first \(\min(R,Q^2)\) rows and columns gives rank
at least a third of their number and a loss below one bit per row.
If \(Q\ge2R\), the matrix is invertible by strict diagonal dominance
and the loss at \(j=R\) is at most \(5/(8\ln 2)<1\).
Use integrality of \(b\). When \(R=o(Q^2)\), take \(j=\rank F\)
in \eqref{eq:minor}.
\end{proof}

\subsection{Proof of the location law}
\begin{proof}[Proof of Theorem~\ref{th:locations}]
The longest gap of rejected weights has length at least
\((n+1-s)/(s+1)\). It has an accepted neighbor. When \(s=n^{o(1)}\)
this supplies an interval of length \(n^{1-o(1)}\) in
Corollary~\ref{cor:exposed}. Hence
\(D_\epsilon(g)\ge n^{\min(\alpha,1/2)-o(1)}\).
The prime construction in Proposition~\ref{prop:prime} gives
\(D_{\epsilon/2}(g)\le n^{\alpha+o(1)}\). Theorem~\ref{th:universal}
gives the second upper bound \(n^{1/2+o(1)}\).
This proves the first exponent, also at tolerance \(\epsilon/2\).

Now \eqref{eq:phigh} costs \(n^{\lambda+o(1)}\) bits, while
\eqref{eq:pack} costs at most \(n^{\min(2\alpha,1)+o(1)}\).
The lower bound \eqref{eq:plow} supplies the matching exponent
\(\min\{\lambda,2\alpha\}\), since \(0\le\lambda\le1\).
\end{proof}

For the shared bit let \(b_n(q)\) be the least precision of a
single product approximating \(\ind_{h\in\{0,n\}}\) within \(1/Q\)
after arbitrary corrections from \(Q\Z\) at each input. Here
\(Q=2^q\) with integer \(q\ge2\), as in the finite model \cite{cui}.
Dividing the product by \(Q\) gives \(\beta=1/Q,\ \epsilon=1/Q^2\)
and
\[
 B_{1/Q^2}(n,\{0,n\},1/Q)=b_n(q)+q .
\]
Indeed the budget on the left must be at least \(q\), by either
diagonal entry. Rescaling gives both directions. In particular the
shared bit and a central weight have the same exponent, but the
diagonal minor in Proposition~\ref{prop:one} uses an interior layer.
It gives no corresponding lower bound of order \(n\log n\) for the
shared bit at \(Q=\Theta(\sqrt n)\).

\section{Open questions}\label{sec:limits}
Theorems~\ref{th:first} and~\ref{th:linear} locate the first
failure of the shortest-relation conjecture and show that the
cost of odd parity can grow exponentially. We have not determined
this cost at every intermediate degree. Even in the critical
window, formula \eqref{eq:finitegamma} gives a limiting variational
problem. It would be useful to evaluate it explicitly away from
even centers.

For the exponential rate, the intervals in
Theorem~\ref{th:intervals} are sufficient ranges. We have not shown
that their endpoints are the ends of the maximal affine pieces,
or that the evaluation in Lemma~\ref{lem:complex} accounts for all
such pieces. At low relative degree, \eqref{eq:origin} leaves a
logarithmic gap.

For error \(\epsilon=n^{-\alpha}\) with \(0<\alpha<1/2\),
Theorem~\ref{th:layers} leaves a factor \(O(\log^{3/2}n)\) between
its lower and upper bounds. At fixed \(\alpha\ge1/2\) the factor
is \(O(\log n)\). For fixed error the one-sided decoder gives
only a constant lower bound. In particular the counterexample
to Conjecture~32 does not settle the motivating trade-off for AND
at errors \(\exp(-\Theta(\log^{r+1}n))\) for general \(r\).

\section*{Verification and relation to earlier work}
The programs in \texttt{anc/} use the Python standard library.
The file \texttt{endpoint.py} checks the circle comparisons,
coefficient sums and binomial moments in Theorem~\ref{th:counter}.
The file \texttt{sharp.py} checks Table~\ref{tab:cuts} and
reconstructs the optimal polynomial from the first 28 values.
It tests all 34 residues by direct evaluation.
The file \texttt{rates.py} uses exact arithmetic in a quadratic
field to check \eqref{eq:expliciterror} and verifies the two
special blocks in Lemma~\ref{lem:max}.
The remaining programs check Appendix~\ref{app:finite} and finite
examples of decoding, interpolation and product precision.
The calculations support the stated instances. The limiting
arguments do not use numerical optimization.

In addition to the exact Python checks in \texttt{anc/}, a separate
partial formalization in Lean~4.37.1 (108 modules depending only on
\texttt{Std}, with no Mathlib or external solver dependencies) checks
71 named theorem statements using only the standard axioms
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound},
replayed by \texttt{leanchecker} and independently checked by
\texttt{con-leche}. That formalization covers the finite-grid and
exact-arithmetic core, including Theorem~\ref{th:additive} (with
explicit additive constant~12 on $[7n/10,105n/116]$ and~26 on the
wider window $[11n/16,105n/116]$), Theorem~\ref{th:counter} and the
exact error and uniqueness at $n=33,d=27$, the exponential odd-parity
separation of Theorem~\ref{th:linear} together with an explicit
even-endpoint witness for every $n\ge33$, finite versions of
Theorems~\ref{th:layers} and~\ref{th:locations},
Theorems~\ref{th:decode} and~\ref{th:universal},
Proposition~\ref{prop:prime}, and the shared-bit rescaling and lower
bound of Section~\ref{sec:products}. The asymptotic first-failure and
Gaussian transition theorems (Theorems~\ref{th:first}
and~\ref{th:profile}), the general affine intervals and global rate
function (Theorems~\ref{th:intervals} and~\ref{th:rate}), the
two-sided shift theorem (Theorem~\ref{th:hankel}),
Section~\ref{sec:high}, the rank and determinant estimates of
Proposition~\ref{prop:one}, and Appendix~\ref{app:finite} rely on the
written proofs here (with Appendix~\ref{app:finite} independently
reproduced by \texttt{anc/transition.py}). Because the Lean project
comprises more than 100 source files, it is maintained separately from
this TeX source archive.

The earlier shared-bit preprint \cite{cui} concerns the target
supported at the two endpoints.
Section~\ref{sec:products} applies the methods here to a broader
class of targets and states the rescaling back to that model.
The results on the first failure, the limiting error, the affine
intervals and the degree exponent are proved here independently
of that preprint.

\appendix
\section{Two finite instances of the transition}\label{app:finite}
We verify the two examples of Section~\ref{sec:profile} already at
\(h=1\). These finite computations are independent of the limiting
arguments. Here \(q=256,\ Y=x-14,\ x=z/(1+z)^2\).
\begin{proposition}\label{prop:finite}
For \(n=14{,}336\), the only shortest relations are \(\pm WY\)
and the shortest odd relations are \(\pm W\).
For \(n=14{,}848\), the only shortest relations are \(\pm W\),
but \(\Gamma_{n,q}>1.076\).
\end{proposition}
\begin{proof}
The following arithmetic uses the definitions of \(H,a,W\) in
Section~\ref{sec:transition}. For both grids, \(\|W\|_1/H<1.3\).
Write \(w(x)=|W(z)|/H\) on the unit circle, so
\[
 w(x)=\left(\frac{1-1/(4x)}{m/n}\right)^{m/2}
       \left(\frac{1/(4x)}{q/n}\right)^{q/2}.
\]
All exponents are integers. Substitution at the endpoints gives
\(w>1/4\) on \([a-7/4,a+9/4]\), and \(w>1/25\) on
\([a-5/2,a+7/2]\), since the maximum at \(a\) is the only turning point.

Suppose \(\|V\|_1\le\|W\|_1\). Its negative projection has the
form \(W\tau S(Y)\) with half-integral coefficients in \(S\).
On an interval of length \(L\), a degree-\(k\) polynomial with
leading coefficient \(b\) and \(k\ge1\) has supremum at least
\(2|b|(L/4)^k\). This follows by rescaling the Chebyshev polynomial
and comparing signs at its \(k+1\) alternating extrema.
On the first interval \(L=4,\ |\tau|>6\), so a nonconstant \(S\)
would give norm greater than \(6H/4\). A nonzero constant \(S\)
is excluded at \(x=a\). Thus \(V=WR(Y)\), \(R\in\Z[Y]\).
On the second interval \(L=6\), hence degree at least seven would
give norm at least \(2H(3/2)^7/25>1.3H\).

It remains to interpolate a polynomial of degree at most six.
In node order \(0,1,-1,2,-2,3,4\), the bounds
\(\lfloor1.3/w(14+j)\rfloor\) on \(|R(j)|\) give the following
lists. The counts include zero and both signs.
\begin{center}\small
\begin{tabular}{@{}rll@{}}
\toprule
 \(n\)& Bounds on values & Counts after successive nodes\\
\midrule
 \(14{,}336\)& \(1,1,1,3,6,12,57\)& \(3,9,15,17,9,9,9\)\\
 \(14{,}848\)& \(1,1,2,2,15,6,22\)& \(3,9,21,19,25,11,11\)\\
\bottomrule
\end{tabular}
\end{center}
To reproduce a column, start with the zero polynomial. At a new
node add all integer multiples of the product of \(Y-j\) over the
earlier nodes that keep the new value within its bound.
The basis is monic triangular. Up to sign the nonzero survivors
for both grids include \(1,Y,1+Y-Y^2\). The additional ones are
\(1-Y^2\) on the first grid and \(1-Y,Y-Y^2\) on the second.

For \(W=(1-z)^m(1+z)^q=\sum c_jz^j\), start at
\(c_{-1}=0,\ c_0=1\) and use
\[
 (j+1)c_{j+1}=(q-m)c_j-(m+q-j+1)c_{j-1}.
\]
This follows by logarithmic differentiation. For \(Wx^\ell\)
replace \(q\) by \(q-2\ell\) and shift by \(\ell\).
Summing absolute coefficients gives the peak bounds used above.
It gives \(0.986<\|WY\|_1/\|W\|_1<0.987\) on the first grid.
Every other listed nonconstant candidate there, and every
nonconstant candidate on the second grid, has ratio above \(1.17\).
These comparisons prove the two minimum statements.

On the second grid the same recurrence gives
\(\|W(49\pm16(Y-1/2))\|_1<52.933\|W\|_1\) for either sign.
In Lemma~\ref{lem:parities}, \(\langle W,e\rangle\) is odd and
\(\langle WY,e\rangle\) integral, so the absolute pairing for at
least one of the two signs is at least \(49+8=57\). Thus
\(\Gamma_{n,q}\ge57/52.933>1.076\).
All the integer and rational comparisons in this appendix are
reproduced by \texttt{anc/transition.py}.
\end{proof}

\goodbreak
\section*{Disclosure on AI Use}
OpenAI Codex was used extensively for mathematical exploration,
including the counterexamples, theorem statements, development and
checking of proofs, programming, comparison with prior work,
bibliographic preparation, drafting, editing, and the separate partial
Lean~4 formalization described above. The accompanying programs in
\texttt{anc/} reproduce finite calculations in exact arithmetic. This
preprint has not been externally peer reviewed.

\end{document}